\documentclass[11pt,twoside]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,textwidth=6.08in,textheight=8.73in,top=1.13in,headheight=22.5pt,headsep=13pt,footskip=32pt,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[scaled=.90]{helvet}
\usepackage{microtype,booktabs,xcolor,tikz,fancyhdr,enumitem,titlesec}
\usetikzlibrary{arrows.meta}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{ink}{HTML}{13334A}
\definecolor{teal}{HTML}{006958}
\definecolor{ruleblue}{HTML}{90ABB1}
\usepackage[colorlinks=true,linkcolor=ink,urlcolor=teal,citecolor=teal,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Joshua Nunley},pdftitle={Pairwise local optimality and rigidity in Gaussian k-means}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{ruleblue}\leaders\hrule height .4pt\hfill}}
\fancypagestyle{opening}{\fancyhf{}\renewcommand{\headrule}{}\fancyfoot[C]{\small\sffamily\color{teal}\thepage}}
\titleformat{\section}{\large\bfseries\color{ink}}{\textcolor{teal}{\thesection}}{.72em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.1ex plus .7ex minus .2ex}{1.0ex}
\titlespacing*{\subsection}{0pt}{1.7ex plus .5ex minus .2ex}{.7ex}
\newtheoremstyle{plainblue}{7pt plus 1pt}{6pt plus 1pt}{\itshape}{}{\color{ink}\bfseries}{.}{.45em}{}
\theoremstyle{plainblue}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries\color{ink}#1}\enspace}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\1}{\mathbf{1}}
\newcommand{\cL}{\mathcal L}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\nm}[1]{\lVert #1\rVert}
\newcommand{\code}[1]{\texttt{\small #1}}
\setlist[enumerate]{leftmargin=2.2em,label=\textup{(\roman*)},topsep=3pt,parsep=1pt,itemsep=2pt}
\allowdisplaybreaks[1]
\newcommand{\gram}{\mathcal G}

\newcommand{\cH}{\mathcal H}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\cov}{\operatorname{Cov}}
\begin{document}
\thispagestyle{opening}
\begin{center}
{\fontsize{22}{25}\selectfont\bfseries\color{ink}
Pairwise local optimality and rigidity\\[2pt] in Gaussian \(\boldsymbol{k}\)-means\par}
\vspace{9pt}
{\large Joshua Nunley\par}
\vspace{4pt}
{\sffamily\small Version 2 \quad December 2026\par}
\end{center}
\vspace{2pt}
\begin{quotation}
\small\noindent\textbf{\color{teal}Abstract.}
For a standard Gaussian in dimension \(d\ge k-1\), every configuration
of \(k\) sites that fails to minimize mean squared distance can be
improved by an arbitrarily small motion of at most two sites.
Every local minimum is a centered regular simplex at the optimal scale.
We prove rigidity by retaining a deficit in the face comparison
used to establish the optimum in a preprint sponsored by T.~Tanaka.
We also prove qualitative stability uniformly in dimension for fixed \(k\).

For two sites every direction gives a population optimum. Which
directions can achieve the best training gain together? As \(d\) and
\(n/d\) tend to infinity, we characterize simultaneous lower bounds on leading
training gains at prescribed Gram matrices for fixed lists of
centered antipodal pairs at the population radius.
Every feasible lower target can be attained with any diverging
sublinear budget of products with the sample matrix and its transpose.
At maximum gain the limiting overlaps form exactly the ultrametric
hierarchies after sign changes. We give a sharp three-direction
deficit estimate. With high probability the shortest path crossing
a fixed acute angle within \(\eps\) of the limiting maximum
in normalized score has length \(\exp(\Theta(\eps^{-1/2}))\).
\end{quotation}
\section{Moving two sites}\label{sec:intro}
Consider a codebook for a Gaussian source. The encoder sends the index
of the nearest site and the decoder returns that site. Knowing the best
achievable distortion tells us how well the code can perform. A different
question arises when we are given a particular codebook and can adjust
only two entries at a time. Can every small adjustment fail to improve
the code even though a better one exists?

Once we know all optimal codebooks, there is a second question.
Rotations preserve the Gaussian law and hence the distortion.
On a finite sample they can make a difference. Even for two sites,
the best empirical orientations have a restricted geometry. We will
characterize it by asking which rotations can work well together on
the same sample.

Let \(X\) have the standard Gaussian law \(\gamma\) on a real Euclidean
space \(E\) of dimension \(d\). For a labeled tuple \(A=(a_i)_{i=1}^k\),
\(k\ge2\), put
\[
  \cL(A)=\E\min_{1\le i\le k}\nm{X-a_i}^{2},
  \qquad \gram(A)_{ij}=\ip{a_i}{a_j}.
\]
A \emph{pairwise local minimum} is a tuple at which, for every pair of
labels, the distortion has a local minimum as a function of the two
selected sites with the others fixed. The neighborhood may depend on
the pair. Changes to just one site are allowed. We impose no initial
separation condition.

Write \(Z_1,\ldots,Z_k\) for independent standard real normals and set
\begin{equation}\label{eq:constants}
 b_k=\E\max_i Z_i,\qquad c_k=1-1/k,\qquad
 t_k=b_k/c_k,\qquad q_k=b_k^2/c_k,\qquad
 H_k=I-\1\1^\top/k.
\end{equation}
The matrix \(t_k^2H_k\) describes a centered regular simplex of
circumradius \(\sqrt{q_k}\). Its labels are fixed throughout.

\newpage
\begin{theorem}[Pairwise optimality]\label{th:main}
If \(d\ge k-1\), the following conditions on \(A\) are equivalent.
\begin{enumerate}
\item \(A\) is a pairwise local minimum.
\item \(A\) is a local minimum in \(E^k\).
\item \(A\) is a global minimum in \(E^k\).
\item \(\gram(A)=t_k^2H_k\).
\item \(\cL(A)=d-q_k\).
\end{enumerate}
Such tuples exist. Any two are related, label by label, by an orthogonal map of \(E\).
\end{theorem}

In this dimension range a site of an optimal tuple is the conditional mean of its cell. Even
among tuples satisfying just these mean equations, affine independence
is enough to force optimality. In the other direction, a suboptimal
solution of the mean equations at or above the dimension threshold admits a
particularly simple improvement. At most two sites move along a common normal to the affine hull,
with possibly opposite signs. The decrease in distortion is at least quadratic in the step
length. Theorem~\ref{th:faces} gives the precise statement.

\begin{theorem}[Dimension and stability]\label{th:dimension}
For every \(d\), the minimum is attained and \(\cL(A)\ge d-q_k\),
with equality precisely for \(\gram(A)=t_k^2H_k\).
Every pairwise local minimum has affine dimension
\(\min(d,k-1)\). If \(d<k-1\), the bound is strict and the maximum
of \(d-\cL(A)\) increases strictly on passing to dimension \(d+1\).
For fixed \(k\) and every \(\eps>0\), there is a \(\delta>0\) such that
in every dimension
\begin{equation}\label{eq:stability}
  \cL(A)\le d-q_k+\delta
   \quad\Longrightarrow\quad
  \max_{i,j}|\gram(A)_{ij}-t_k^2(H_k)_{ij}|<\eps .
\end{equation}
\end{theorem}

This last assertion gives no numerical modulus. It allows both the
sites and their ambient dimension to vary. We make no assertion about
the convergence of an iterative algorithm.

\subsection{Earlier results and the equality question}

The terminology of principal points and self-consistent sets goes back
to work including \citet{flury}, \citet{tarpeyli} and \citet{tarpey}.
\citet{gou} attribute the regular simplex question to
\citet[Section 5.1]{tarpey}. They proved optimality and uniqueness for
three sites. \citet{jandhyala} treated four sites in three dimensions.

The recent preprint \citet[Theorem 1.1]{tanaka} establishes the
dimension-free lower bound and its attainment by the scaled simplex
for \(d\ge k-1\), with a Lean formalization. It identifies Toru Tanaka
as human sponsor and submitter of an AI-produced proof. Its Remark~1.3
leaves uniqueness at zero noise unasserted. Even a classification of all
global minimizers would leave open whether there are suboptimal local
minima. Theorem~\ref{th:main} rules these out by giving a test involving
at most two sites at a time.

For equal-norm codebooks, \citet[Corollary~21]{goulong16}
derive uniqueness conditional on the Gaussian maximum comparison
of \citet[Corollary~2.7]{mulgund}. For sixteen sites, Gou and Long
(Theorem~18 and Corollary~20)
prove strict local optimality of the scaled simplex modulo rotations in
dimensions sixteen and above. Restricting to the span gives the
same conclusion in dimension fifteen. Their Proposition~19 exhibits a
negative curvature direction for the eight-dimensional cross-polytope
embedded in a higher dimension. Theorem~\ref{th:faces} below explains
why an unused direction exposes a failure of optimality at \emph{any}
distinct centroidal configuration other than the scaled simplex.
The motion requires at most two nonzero velocities.

\lead{The equality argument.}
The two-site matrix tests have a precedent in the stability conditions
of \citet[Definition~4.1 and Proposition~4.2]{tanaka}.
Theorem~7.2 there gives rigidity under those conditions and applies it
to maximizers of a smoothed objective. A fixed centroidal tuple for the
ordinary problem need not solve the smoothed equations. Moreover,
in a limit of diagrams a face may disappear. Our proof keeps the sites
fixed and smooths only the comparisons against the other competitors
on a displaced tie plane.

We use the two axes of gap densities, the normal quadratic correction
and the matching of singular tails from \citet[especially Theorem~6.3]{tanaka}.
That paper credits the adjacent-facet argument of \citet{jin} and
a shared-label cost in \citet{placement}. We keep three nonnegative
terms in the comparison. First, the resulting bound on a product
forces every pair to share a genuine face. This excludes collinear
triples and permits passage to the limit on \emph{displaced} sections.
Only then do we show that each of the three terms vanishes at every
matched level. Equality of the resulting Gaussian sections determines
the edge lengths.

The proof below starts with the population objective. Section~\ref{sec:matrix}
derives the matrix tests and explains how they detect an improving
move. Sections~\ref{sec:pl}--\ref{sec:recover} prove their rigidity.
Section~\ref{sec:finish} fixes the scale and deals with existence and
stability.

Section~\ref{sec:joint} states the sample results and introduces
a description by finite matrices. Section~\ref{sec:blockproof}
derives the angle classification from that description.
Sections~\ref{sec:realize} and~\ref{sec:allfits} establish the
description by a product algorithm and a matching comparison.
Sections~\ref{sec:triangles} and~\ref{sec:treepath} quantify the cost
of three prescribed angles and of a continuous path.
Section~\ref{sec:lean} identifies the formal statements and
describes the role of AI in this work.

\section{The population objective and its face matrix}\label{sec:matrix}

Write
\[
 S_i(x)=\ip{a_i}{x}-\tfrac12\nm{a_i}^2,\quad
 J(A)=\E\max_i S_i(X),\quad \cL(A)=d-2J(A).
\]
For distinct sites define the closed cells \(V_i=\{S_i\ge S_j\ \forall j\}\)
and their probabilities \(p_i=\gamma(V_i)\). Each contains an open ball
about its site. The ties have measure zero. Let \(P=\diag(p_i)\). Call \(A\)
\emph{centroidal} when
\begin{equation}\label{eq:centroid}
  \int_{V_i}\ip{u}{x}\,\dd\gamma(x)=p_i\ip{u}{a_i}
  \qquad(i=1,\ldots,k,\ u\in E).
\end{equation}
Then \(\sum_i p_i a_i=0\).

For \(i\ne j\), abbreviate
\[
  l=\nm{a_i-a_j},\quad n=(a_i-a_j)/l,\quad
  e=(\nm{a_i}^2-\nm{a_j}^2)/2,\quad
  M_{ij}(x)=S_i(x)-S_j(x)=l\ip{n}{x}-e.
\]
Denote by \(\varphi\) the standard normal density on the line. The density
of \(M_{ij}(X)\) is \(\rho(s)=\varphi((s+e)/l)/l\).
Let \(Q_s\) be orthogonal projection onto \(M_{ij}=s\), so that
\[
 Q_s x=x+\frac{s-M_{ij}(x)}{l^2}(a_i-a_j).
\]
For two score shifts \(v,w\) applied to \(i,j\), define
\begin{align}
 C(v,w)&=\{x:M_{ir}(Q_{w-v}x)+v\ge0\text{ for all }r\ne i,j\},\notag\\
 T(v,w)&=\gamma(C(v,w)),\qquad F(v,w)=\rho(w-v)T(v,w).\label{eq:sections}
\end{align}
We keep the unused coordinate along \(n\) in \(C\), so all these
cylinders live in \(E\). In formulas with a fixed pair we suppress the
subscripts \(ij\). Interchanging the pair exchanges the arguments of
\(F\) and \(T\). The face weights and matrix are
\begin{equation}\label{eq:matrix}
 w_{ij}=F_{ij}(0,0),\qquad \ell_i=\sum_{j\ne i}w_{ij},\qquad
 (Lh)_i=\sum_{j\ne i}w_{ij}(h_i-h_j),\qquad B=P-L.
\end{equation}
In particular \(D_i=B_{ii}=p_i-\ell_i\), \(B_{ij}=w_{ij}\) for \(i\ne j\),
and \(B\1=p\). The \emph{two-site tests} ask that
\begin{equation}\label{eq:test}
   D_i x^2+2w_{ij}xy+D_j y^2\ge0
   \qquad (i\ne j,\ x,y\in\R).
\end{equation}

\begin{theorem}[Face rigidity and escape]\label{th:faces}
Let the sites be distinct and centroidal, in any dimension. The two-site
tests, affine independence of the sites, and
\(\gram(A)=t_k^2 H_k\) are equivalent. In these cases
\(p_i=1/k\) for all \(i\) and \(B=pp^\top\).
If the tests fail, then for any unit \(u\) perpendicular to all sites
there exist \(h\in\R^k\) supported on at most two labels and \(c>0\) such
that, for every sufficiently small \(t\ne0\),
\begin{equation}\label{eq:escape}
  \cL\big((a_i+t h_i u)_i\big)+ct^2<\cL(A).
\end{equation}
\end{theorem}

\lead{A square that improves by moving two vertices.}
Put \(a=\sqrt{2/\pi}\) and take the four sites \((\pm a,\pm a,0)\)
in \(\R^3\). The cells are quadrants in the first two coordinates
times the third axis. Each has probability \(1/4\) and conditional
mean equal to its site, since \(\E|X_1|=a\). For the adjacent
sites \((a,a,0)\) and \((-a,a,0)\), the gap is \(2aX_1\). Its density
at zero is \(\varphi(0)/(2a)=1/4\). On the tie plane the pair wins
when \(X_2\ge0\), which contributes a factor \(1/2\). Thus an adjacent
face has weight \(1/8\). Opposite cells meet only along a line and
their weight is zero. Every diagonal entry is \(D_i=1/4-2(1/8)=0\).
Yet on the adjacent pair the test at \((x,y)=(1,-1)\) gives
\[
              D_i-2w_{ij}+D_j=-1/4 .
\]
Moving those two sites in opposite directions along the third axis
therefore improves the square for every sufficiently small nonzero step,
by Lemma~\ref{lem:gain} below. The diagonal entries alone miss this
descent direction. This calculation leaves one-site local minimality open.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\begin{scope}[x=1.49cm,y=1.47cm]
\draw[ruleblue,densely dashed] (-1.35,0)--(1.35,0);
\draw[ruleblue,densely dashed] (0,-.39)--(0,1.63);
\foreach \x/\lab in {-1/i,1/j}{
  \fill[ink] (\x,0) circle (2pt) node[below=3pt] {\(a_{\lab}\)};
}
\fill[ink] (.4,1.5) circle (2pt) node[right=3pt] {\(a_r\)};
\foreach \x/\y/\lab in {-.75/1.17/{(0,s)},0/.97/{(\frac s2,\frac s2)},.75/.77/{(s,0)}}{
  \draw[teal,very thick,->] (\x,\y)--(\x,-.37);
  \fill[teal] (\x,\y) circle (1.9pt);
  \node[below=2pt] at (\x,-.37) {\(\lab\)};
}
\draw[ink,densely dotted] (-1.15,1.277)--(1.15,.663);
\end{scope}
\begin{scope}[shift={(3.3cm,0cm)},x=1.25cm,y=1.47cm]
\foreach \x/\y/\lab in {0/1.17/{C(0,s)},1.42/.97/{C(\frac s2,\frac s2)},2.84/.77/{C(s,0)}}{
 \fill[teal!9] (\x-.54,-.37) rectangle (\x+.54,\y);
 \draw[teal,thick] (\x-.54,\y)--(\x+.54,\y);
 \draw[teal,->] (\x,\y)--(\x,-.37);
 \node[above=2pt] at (\x,\y){\(\lab\)};
}
\draw[ruleblue,densely dashed] (-.63,0)--(3.47,0);
\end{scope}
\end{tikzpicture}
\caption{Three displaced ties for a scalene triangle. On the left each
ray is the part of a tie line beating \(r\), labeled by the shifts
\((v,w)\). On the right each ray is pulled back under projection to a
half-plane, shown in a separate window. The three boundary heights
differ here. The proof of rigidity will force them to agree under
the centroid and two-site conditions.}
\label{fig:sections}
\end{figure}

\subsection{Offsets and first moments}

Conditioning a standard Gaussian on \(M_{ij}=s\) amounts to replacing
its coordinate along \(n\) by \((s+e)/l\). For completeness, on the
product of \(E\) with an auxiliary normal coordinate, the map
\[
  (x,y)\longmapsto \big(x+(y-\ip{n}{x})n,\ \ip{n}{x}\big)
\]
is a linear involution preserving the sum of squared norms. Its absolute
determinant is one. A change of variables and then a scalar substitution
give, for any integrable \(g\),
\begin{equation}\label{eq:dis}
 \E g(X)=\int_\R \rho(s-v)\,\E g(Q_{s-v}X)\,\dd s .
\end{equation}
Thus \(F(0,s)\,\dd s\) on \(s>0\) is the gap law restricted to the
event that \(i\) wins. For a centroidal tuple,
\begin{equation}\label{eq:moment}
 \int_0^\infty F(0,s)\,\dd s=p_i,\qquad
 \int_0^\infty s F(0,s)\,\dd s=\frac{l^2}2 p_i ,
\end{equation}
since \(M_{ij}(a_i)=l^2/2\). The first equality holds for all distinct sites.

Write \(p_i(z)\) for the probability that \(S_i+z_i\) wins and
\(\cH(z)=\E\max_i(S_i(X)+z_i)\). We have \(p_i(0)=p_i\) and
\(\cH(0)=J(A)\).
\begin{lemma}\label{lem:deriv}
For distinct sites and every fixed \(z\in\R^k\),
\[
    \left.\frac{\dd}{\dd t}p_i(tz)\right|_{t=0}=(Lz)_i .
\]
For any \(u\in E\), taking \(z_i=\ip{u}{a_i}\) gives
\[
   (Lz)_i=\int_{V_i}\ip{u}{x}\,\dd\gamma(x).
\]
Consequently a centroidal tuple satisfies \(BA=0\), with sites written as rows.
\end{lemma}

\begin{proof}
Apply the changes to the inequalities defining \(V_i\) one at a time.
When \(M_{ij}\ge0\) is changed to \(M_{ij}\ge-t(z_i-z_j)\), the change in
probability, with its sign, is
\[
   \int_{-t(z_i-z_j)}^0 \rho(s)\,
     \PP\{M_{ir}(Q_sX)+t b_r\ge0\text{ for }r\ne i,j\}\,\dd s .
\]
Here \(b_r\) is \(z_i-z_r\) for comparisons already changed and zero
otherwise. At \(s=0\) no third comparison vanishes with positive
probability. Indeed, on the tie plane it either has nonzero linear
part or it is constant. A zero constant would make the two bisectors
of \(i\) with \(j\) and \(r\) coincide. Reflection of \(a_i\) across that
plane would give both \(a_j\) and \(a_r\), contradicting distinctness.
Thus the integrand converges to \(w_{ij}\) jointly at \((t,s)=(0,0)\)
by dominated convergence. Rescale the interval to unit length and sum.

For \(z_i=\ip{u}{a_i}\), the shifted winner at \(x\) is the original
winner at \(x+tu\). Hence
\[
 p_i(tz)=\int_{V_i}\exp\big(t\ip{u}{x}-t^2\nm{u}^2/2\big)\,\dd\gamma(x)
 \ge p_i(1-t^2\nm{u}^2/2)+t\int_{V_i}\ip{u}{x}\,\dd\gamma(x).
\]
Equality at zero identifies the derivatives. Equation~\eqref{eq:centroid}
now gives \(BA=0\).
\end{proof}

If \(A\) is centroidal and affinely independent, row \(i\) of
\(B-pp^\top\) sums to zero and its linear combination of the sites
vanishes. Thus \(B=pp^\top\) by affine independence. In particular the
tests hold. The converse is the main issue.

\subsection{A two-site improvement}\label{sec:push}

Suppose \(d>0\) and \(A\) is a pairwise local minimum. If a label is
duplicated, move one copy an arbitrarily small distance to a new
location. All old locations remain available, and the new one strictly
improves the distance on an open ball. Hence the sites are distinct.
Moving label \(i\) by \(tu\) and keeping the assignments fixed gives
a lower bound on the new \(J\) with increment
\[
   t\int_{V_i}\ip{u}{x-a_i}\,\dd\gamma(x)-t^2p_i\nm{u}^2/2 .
\]
The linear term vanishes, proving~\eqref{eq:centroid}.

Now let \(A\) be any distinct tuple and \(u\) a unit vector perpendicular
to all its sites. For velocities \(h_i\), write \(A(r)=(a_i+r h_i u)_i\).
Put \(z_i=yh_i\) and \(q_i=-h_i^2/2\). Exchanging the normal coordinate
along \(u\) with an independent standard normal \(Y\), as in~\eqref{eq:dis},
gives
\[
  J(A(r))=\E_Y\cH(r z+r^2q),\qquad y=Y .
\]
At any offset, keeping the assignment gives the supporting inequality
\(\cH(b)\ge\cH(a)+p(a)^\top(b-a)\).

For comparison, specializing the distortion Hessian of
\citet[Proposition~8]{liupages} to displacements \(h_i u\)
with \(u\) a common unit normal gives \(2h^\top B h\).
Indeed the interior terms give \(2\sum_i p_i h_i^2\).
Under the Gaussian surface measure normalized on a positive face, the coordinate \(\ip{u}{X}\) retains its standard
Gaussian law, so the boundary terms subtract
\(2\sum_{i<j}w_{ij}(h_i-h_j)^2\).
We need only a lower bound on the gain. The next argument obtains it
from the first derivatives in Lemma~\ref{lem:deriv} by taking finitely
many supporting inequalities before integrating over the normal coordinate.

\begin{lemma}\label{lem:gain}
If \(h^\top B h<0\), there are \(c>0\) and an integer \(m\ge1\)
such that \(J(A(mt))>J(A)+ct^2\) for all sufficiently small \(t\ne0\).
\end{lemma}
\begin{proof}
For \(t\ne0\) consider
\[
 G_t(y)=\frac{\cH(mt z+(mt)^2q)-\cH(0)-mt p^\top z}{t^2}
              -m^2 p^\top q .
\]
Support at the origin gives \(G_t\ge0\).
Apply the same inequality on the \(m\) steps from \(0\) to \(mt z\)
and once more for the displacement \((mt)^2q\). This yields
\begin{align*}
 G_t(y)&\ge \sum_{r=0}^{m-1}\frac{(p(rt z)-p)^\top z}{t}
              +m^2(p(mt z)-p)^\top q\\
 &\hspace{12mm}\longrightarrow
   g(y):=\tfrac12m(m-1)y^2 h^\top Lh
       \qquad(t\to0),
\end{align*}
where the limit is that of the lower bound, by Lemma~\ref{lem:deriv}.
The weights are nonnegative, so \(g\ge0\). Dominated convergence for
\(\min(G_t,g)\) gives
\[
 \liminf_{t\to0}\frac{J(A(mt))-J(A)}{t^2}
   \ge m^2p^\top q+\tfrac12m(m-1)h^\top Lh .
\]
Here \(\E Y=0\) and \(\E Y^2=1\). After division by \(m^2\), the right
side tends to \(-h^\top B h/2>0\). Fix a sufficiently large \(m\).
\end{proof}

If~\eqref{eq:test} fails, take \(h\) supported on the offending pair.
Absorbing \(m\) into \(h\) gives~\eqref{eq:escape}. Thus any pairwise
local minimum with a spare normal direction passes all the tests.
The argument needs only first derivatives of cell probabilities and
has no smoothness assumption on the combinatorics of the diagram.

\section{Gaussian midpoints}\label{sec:pl}

We give the precise comparison and equality facts used below. The integral comparison is the midpoint form of the
Pr\'ekopa--Leindler inequality. For the related Gaussian set equality
problem in the sharper Ehrhard--Borell inequality, see \citet{shenfeld}. The following proofs also
explain how to keep the formal argument within elementary integration
and finite-dimensional convexity.

\begin{lemma}[Midpoint integration]\label{lem:midint}
Let \(f,g,h\) be positive continuous functions on \(E\), each bounded
by a constant times \(K(x)=\exp(-\nm{x}^2/2)\). If
\(h((x+y)/2)^2\ge f(x)g(y)\) for every \(x,y\), then
\((\int h)^2\ge\int f\int g\) for Lebesgue integrals.
On the real line it suffices that all three functions be integrable.
\end{lemma}
\begin{proof}
On the line let \(\bar f(x)=\int_x^\infty f\), and similarly for \(g\).
Set \(\alpha^2=\int g/\int f\), \(\alpha>0\). Match \(x\) to \(y=y(x)\)
by \(\bar g(y)=\alpha^2\bar f(x)\). The map is increasing onto the
line and \(y'=\alpha^2 f(x)/g(y)\). Then
\[
 h((x+y)/2)\frac{1+y'}2
       \ \ge\ \sqrt{f(x)g(y)y'}=\alpha f(x).
\]
Integration proves the claim by substitution. In higher dimension
identify \(E\) isometrically with a coordinate space and integrate out
one variable at a time. For every fixed pair of remaining arguments,
the one-dimensional comparison gives the midpoint hypothesis for
the marginals, which are still positive, continuous by domination, and
bounded by multiples of the remaining kernel. Iteration proves the
result, with dimension zero immediate.
\end{proof}

\begin{lemma}[Strictness for sections]\label{lem:sets}
Suppose \(A,B,C\) are closed convex sets of positive Gaussian measure
with \((A+B)/2\subset C\). If \(\nm{a-b}\ge r\ge0\) on \(A\times B\), then
\[
       \gamma(A)\gamma(B)\le e^{-r^2/4}\gamma(C)^2 .
\]
In particular, equality \(\gamma(A)\gamma(B)=\gamma(C)^2\)
forces \(A=B=C\).
\end{lemma}
\begin{proof}
Write \(d_A\) for distance to \(A\) and similarly for \(B,C\).
For \(m=(x+y)/2\) and \(D=d_A(x)+d_B(y)\) we have
\(2d_C(m)\le D\) and \(r\le\nm{x-y}+D\). Hence
\(r^2/4\le\nm{x-y}^2/4+rD/2\), by the tangent inequality for the square.
Also \(K(m)^2=K(x)K(y)e^{\nm{x-y}^2/4}\).
Lemma~\ref{lem:midint} applies to
\[
 K e^{-(N+r/2)d_A},\qquad K e^{-(N+r/2)d_B},\qquad
 e^{-r^2/8}K e^{-N d_C}.
\]
Let \(N\to\infty\) and normalize the integrals to get the bound.

For strictness, suppose, after interchanging \(A,B\) if necessary,
that a point of \(A\) lies outside \(B\). Separate it from \(B\) by
a unit linear functional \(v\). Choose a cut \(a>\sup_B v\) below the
value at that point. The upper piece \(A^+=A\cap\{v\ge a\}\) has a
positive fraction \(q\) of the mass of \(A\). Indeed, a positive-mass
convex set is full dimensional, and its interior is dense in it.
If \(q=1\), apply the strict bound to \(A^+,B,C\).
Otherwise choose a cut \(b\) of \(B\) with the same upper fraction
\(q\). Such a cut exists since hyperplanes are null.
Cut \(C\) at \((a+b)/2\). The two upper pieces of \(A,B\) are
separated by at least \(a-\sup_B v>0\), and their midpoints belong to
the upper piece of \(C\). Thus
\(\gamma(C^+)>q\sqrt{\gamma(A)\gamma(B)}\).
The lower pieces give the weak inequality with factor \(1-q\).
Both pieces of \(C\) have interior by the midpoint inclusions.
Adding gives strictness. If \(A=B\), inclusion in \(C\) and equal mass
give \(A=C\) by the same interior argument.
\end{proof}

\section{Regularization of one face}\label{sec:soft}

Fix \(i\ne j\) in a tuple of distinct sites. For a
positive integer \(N\) set \(\sigma_N(r)=(1+\exp(-Nr))^{-1}\) and put
\begin{align*}
 T_N(v,w)&=\E\prod_{r\ne i,j}
     \sigma_N\big(M_{ir}(Q_{w-v}X)+v\big),\\
 F_N(v,w)&=\rho(w-v)T_N(v,w),\qquad
 W_N(v)=\int_0^\infty F_N(v,s)\,\dd s .
\end{align*}
Only the competitors outside the pair are smoothed. On the displaced
tie plane the slacks of these comparisons are identical whether
computed from \(i\) or \(j\), so reversal of the pair still exchanges
\(v,w\).

\begin{lemma}\label{lem:soft}
The functions \(T_N,F_N,W_N\) are positive, continuous and log
concave. The partial derivatives of \(F_N\) exist on the axes, and
\(W_N'(0)=\int_0^\infty\partial_v F_N(0,s)\,\dd s\). For a centroidal tuple,
\begin{align}
 F_N(0,0)&\longrightarrow w_{ij},\notag\\
 E_{i,N}:=\frac2{l^2}\int_0^\infty sF_N(0,s)\,\dd s-W_N'(0)
       &\longrightarrow D_i .\label{eq:axislimit}
\end{align}
The same conclusion holds with \(i,j\) interchanged.
\end{lemma}
\begin{proof}
The slacks inside the product are affine in \(X,v,w\). The factors lie
in \((0,1]\) and their derivatives in the slack have absolute value at
most \(N\). Thus the expectation can be differentiated by domination.
For \(|v|\le R\), the density \(F_N(v,s)\) and its first partial
derivatives are bounded by
\(C_{R,N}(1+|s|)\exp(-s^2/(4l^2))\) for a constant depending also
on the sites. This justifies differentiation and integration along the
axes.

Each \(\sigma_N\) is log concave, as is the Gaussian kernel. Apply
Lemma~\ref{lem:midint} in the \(X\) variable to obtain midpoint log
concavity of \(T_N\), hence log concavity by continuity. Multiplication
by \(\rho(w-v)\) preserves it. To handle the half-line, integrate
\(F_N(v,s)\sigma_M(s)\) over the whole line, applying the
one-dimensional comparison. Let \(M\to\infty\) to get the midpoint
inequality for \(W_N\), then use continuity again.

At the origin third ties are null by the bisector argument in Lemma~\ref{lem:deriv}, giving the first limit by dominated convergence.
To obtain the two parts of the second limit write
\[
 U_N(v,x)=\1_{\{M_{ij}(x)+v\ge0\}}\prod_{r\ne i,j}\sigma_N(M_{ir}(x)+v).
\]
By~\eqref{eq:dis},
\[
 W_N(v)=\E U_N(v,X),\qquad
 \int_0^\infty s F_N(0,s)\,\dd s=\E[M_{ij}(X)U_N(0,X)] .
\]
All comparisons in the ambient space have null ties at any fixed
offset. Consequently \(W_N(v)\to p_i(v e_i)\), with \(e_i\) the \(i\)-th
coordinate vector, and the moment converges to \(l^2p_i/2\)
by~\eqref{eq:moment}.

For \(a>0\) bracket \((\log W_N)'(0)\) between the chord slopes
from \(0\) to \(a\) and from \(-a\) to \(0\). For sufficiently small
\(a\) the limiting probabilities at those points are positive.
Taking \(N\to\infty\) and then \(a\downarrow0\), Lemma~\ref{lem:deriv}
gives \(W_N'(0)\to\ell_i\). This argument controls the derivative
without differentiating a limiting face density.
\end{proof}

An equivalent shortcut for this last step uses a lower support for
\(p_i(v e_i)\). Change one comparison \(M_{ir}\ge0\) to \(M_{ir}\ge-v\)
at a time, always starting from the original cell, and add the individual
probability changes to \(p_i\). The result is a lower bound, since for
\(v>0\) the individual gains are disjoint up to ties, and for \(v<0\)
the losses obey the union bound. It agrees at zero and has derivative
\(\ell_i\). This suffices for both chord bounds and is the version
used in the formal proof.

\subsection{A deficit along matched tails}

For the moment keep \(N\) fixed and abbreviate
\[
 F_*=F_N,\quad T_*=T_N,\quad f(s)=F_*(0,s),\quad
 g(t)=F_*(t,0),\quad w_*=f(0)=g(0).
\]
Use \(E_i^*=E_{i,N}\) and \(E_j^*=E_{j,N}\) for the two orientations.
For \(s,t>0\) put
\begin{align*}
 \kappa_i(s)&=(\partial_v F_*-\partial_w F_*)(0,s)-2s f(s)/l^2,\\
 R(s,t)&=2\log T_*(t/2,s/2)-\log T_*(0,s)-\log T_*(t,0),\\
 \Psi(z)&=z-1-\log z\qquad(z>0).
\end{align*}
The last two quantities are nonnegative. Since \(\int_0^\infty f'=-w_*\),
\begin{equation}\label{eq:intk}
 w_*-\int_0^\infty\kappa_i(s)\,\dd s=E_i^* .
\end{equation}
The analogous formula for \(j\) uses the transposed density.

Match \(s=x(u)\) to \(t=y(u)\) by
\begin{equation}\label{eq:match}
   \int_s^\infty\frac{f(z)}z\,\dd z
        =u=\int_t^\infty\frac{g(z)}z\,\dd z,\qquad 0<u<\infty .
\end{equation}
These strictly decreasing tails diverge at zero since \(w_*>0\);
they tend to zero at infinity. Thus \(x'=-s/f(s)\) and \(y'=-t/g(t)\).

Why use the factors \(1/z\) in these tails? We need to compare
\(f(s)\) and \(g(t)\) at different arguments. In logarithmic
coordinates the two tails give
\[
  \frac{x'(u)}{x(u)}=-\frac1{f(x(u))},\qquad
  \frac{y'(u)}{y(u)}=-\frac1{g(y(u))}.
\]
Thus differentiating \(s/t\) produces a difference of reciprocal
densities times \(s/t\). This is what turns a logarithmic
tangent estimate into the nonnegative remainder \(\Psi(f(s)/g(t))\).
The other orientation supplies the reciprocal factor \(t/s\).
We will multiply the two bounds before taking a limit, so neither
ratio needs an endpoint estimate.

\begin{lemma}[Face deficit]\label{lem:deficit}
Suppose \(E_i^*,E_j^*>0\). For every \(0<a<b\),
\begin{equation}\label{eq:deficit}
 w_*^2-E_i^*E_j^*
 \ \ge\ E_j^*\int_a^b\frac{s}{t}\left(
   \frac{(s-t)^2}{2l^2}+R(s,t)+\Psi\left(\frac{f(s)}{g(t)}\right)
                              \right)\dd u .
\end{equation}
\end{lemma}

\begin{proof}
On the segment from \((0,s)\) to \((t,0)\), the initial directional
derivative of \(\log T_*\) dominates twice the increase up to the
midpoint. The log normal factor has constant second derivative
\(-(s+t)^2/l^2\) in the segment parameter. Adding gives
\begin{align}
 \log\frac{g(t)}{f(s)}
 &\le\frac{t\partial_v F_*(0,s)-s\partial_w F_*(0,s)}{f(s)}
          -\frac{(s+t)^2}{2l^2}-R(s,t)\notag\\
 &=\frac{(t-s) f'(s)+t\kappa_i(s)}{f(s)}
          -\frac{(s-t)^2}{2l^2}-R(s,t).\label{eq:tangent}
\end{align}
Use the balance function from \citet[Theorem 6.3]{tanaka},
\[
 U_i(u)=\int_s^\infty\kappa_i(z)\,\dd z+ f(s)(s/t-1).
\]
Differentiating along~\eqref{eq:match} gives
\[
 U_i'(u)=\frac{s}{t}\left(
     \frac{(t-s) f'(s)+t\kappa_i(s)}{f(s)}-1+\frac{f(s)}{g(t)}
                 \right).
\]
By~\eqref{eq:tangent} this dominates the integrand of~\eqref{eq:deficit}.
At \(u\downarrow0\), \(s\to\infty\), so the integral of \(\kappa_i\)
and \(f(s)\) tend to zero, while \(f(s)s/t\ge0\). Thus \(U_i\) is
nonnegative and increasing in the weak sense. The same holds for \(U_j\).

For \(u>b\) we have
\[
 U_i(b)+ f(s)-\int_s^\infty\kappa_i(z)\,\dd z\ \le\ f(s)s/t.
\]
The left side tends to \(U_i(b)+E_i^*>0\) as \(u\to\infty\)
by~\eqref{eq:intk}. Multiply this inequality and its reverse-label
counterpart once both left sides are positive. The ratios cancel before
the limit is taken, giving
\[
       (U_i(b)+E_i^*)(U_j(b)+E_j^*)\le w_*^2 .
\]
Retaining \(E_j^* U_i(b)\) and using
\(U_i(b)\ge\int_a^b U_i'(u)\,\dd u\) proves the claim.
\end{proof}

\section{Recovering the unsmoothed diagram}\label{sec:recover}

We return to the assumptions of Theorem~\ref{th:faces} and suppose
that the two-site tests hold. In particular \(D_i\ge0\) and
\(w_{ij}^2\le D_iD_j\). If \(D_i=0\), its whole row vanishes, contradicting
\(B\1=p>0\). Thus all \(D_i>0\).

\subsection{First take the limit of the product}

For every pair, Lemma~\ref{lem:soft} ensures positivity of both
corrected quantities for large \(N\). Lemma~\ref{lem:deficit} then
gives \(w_*^2\ge E_i^*E_j^*\). Passing just this inequality to the
limit and using the test in the other direction yields
\begin{equation}\label{eq:facet}
       w_{ij}^2=D_iD_j>0\qquad(i\ne j).
\end{equation}
In particular \(B\) is the outer product of the vector
\((\sqrt{D_i})_i\) with itself. The row sums \(p\) sum to one, so this
vector equals \(p\) and \(B=pp^\top\).

Every pair now has a patch of its bisector on which both tied sites
strictly beat all others. Indeed the section has positive measure
and the third ties are null. No three sites can be collinear, since
the middle site would be strictly closer than the outer sites everywhere
on their bisector. Consequently every comparison against a third site
has nonzero linear part on every translated tie plane, at all offsets.
This stronger assertion is what permits taking the next limit.

\subsection{Then take the limit at every matched level}

Return to \(F,T\) of~\eqref{eq:sections}. If \((v_N,w_N)\to(v,w)\), then
\[
        T_N(v_N,w_N)\longrightarrow T(v,w),\qquad
        F_N(v_N,w_N)\longrightarrow F(v,w)
\]
by dominated convergence, since each limiting slack is almost surely
nonzero. The same argument gives continuity of the limiting profiles.
The limits are log concave in the multiplicative sense, allowing
zeros, by the inequalities for \(T_N,F_N\).

Use \(f_0(s)=F(0,s)\), \(g_0(t)=F(t,0)\) in~\eqref{eq:match} and denote
the new inverses by \(x_0,y_0\). Each density is positive at zero
and on an interval extending up to a finite or infinite right endpoint.
The corresponding tail decreases strictly on the positive part of
this interval, from infinity to zero, so the matching is unique at
each \(u>0\). At any fixed positive argument the approximating tails
converge by Gaussian domination away from zero. If \(u_N\to u>0\),
then \(x_N(u_N)\to x_0(u)\). To see this, bracket \(x_0(u)\) between
two nearby positive arguments in the positive support. The limiting
tails strictly straddle \(u\), and hence so do the approximating tails
relative to \(u_N\) for large \(N\). The same holds for \(y_N\).

At these limiting arguments the corresponding values of \(T\) are
positive, and the midpoint value is positive by log concavity. Thus
the entire integrand on the right of~\eqref{eq:deficit} converges
along every sequence \(u_N\to u>0\). If its limit at one such \(u\)
were positive, it would be bounded below by a positive constant on
some interval \([u,u+\eta]\) for all large \(N\). Failure of this
claim would give a contradicting subsequence with levels tending to
\(u\). But \(E_j^*\to D_j>0\) and the left side of~\eqref{eq:deficit}
tends to zero by~\eqref{eq:facet}. Each nonnegative term therefore
vanishes separately. For \(s=x_0(u)\) we have
\begin{equation}\label{eq:three}
   s=y_0(u),\qquad f_0(s)=g_0(s),\qquad
   T(s/2,s/2)^2=T(0,s)T(s,0).
\end{equation}
Here we used that \(\Psi\) vanishes only at one.

The ranges of the inverse tails agree and contain every positive
argument of positive density on the respective axes. Hence the
densities agree on the entire positive half-line. By~\eqref{eq:moment}
their integrals are \(p_i=p_j\). The slacks in~\eqref{eq:sections} are
affine in the point and both parameters. Thus the midpoint of any
two points in \(C(0,s),C(s,0)\) belongs to \(C(s/2,s/2)\).
Lemma~\ref{lem:sets} and~\eqref{eq:three} give
\begin{equation}\label{eq:cyl}
             C(0,s)=C(s/2,s/2)=C(s,0)
             \quad\text{whenever }s>0,\ f_0(s)>0 .
\end{equation}
This is equality of closed sets, which lets us use points on their boundaries.

\subsection{Reading an edge from a boundary point}

Fix a third label \(r\). On the strict \(ir\) patch take a point \(x\)
and put \(s=M_{ij}(x)>0\). Then \(Q_s x=x\). At \(x\) the \(r\)
comparison of \(C(0,s)\) is tight and all other comparisons are
strict. Its nonzero transverse linear part shows both that \(x\)
is a boundary point and that the section has interior. Thus \(f_0(s)>0\)
and~\eqref{eq:cyl} applies.

If the \(r\) comparison were strict at \(x\) in \(C(s,0)\), all
comparisons would be strict there for the midpoint parameters,
making \(x\) interior to the same set. The slack is therefore zero
at both ends. Subtracting gives
\[
     0=s-\frac{2s}{l^2}\ip{a_i-a_r}{a_i-a_j},
     \qquad\text{so}\qquad
     \nm{a_i-a_r}=\nm{a_j-a_r}.
\]
All pair distances are equal, which is automatic for \(k=2\).
The equal cell masses and~\eqref{eq:centroid} give \(\sum_i a_i=0\).
Multiplication of the matrix of squared distances on both sides by
\(H_k\) gives \(-2\gram(A)=-l^2 H_k\). In particular the sites are
affinely independent. It remains to identify the scale.

\section{Scale, existence and dimension}\label{sec:finish}

\subsection{What the Gram matrix determines}

Two labeled tuples in the same space with equal Gram matrices are
related by an orthogonal map. One elementary proof aligns them one
label at a time. If the next pair of vectors is unequal, reflection in
the hyperplane perpendicular to their difference sends one to the other
because they have equal norm. Every already aligned vector is fixed
because its inner products with the two vectors agree. Gaussian
invariance now gives equality of \(J\). The same conclusion about \(J\)
holds for tuples in different spaces with equal Gram matrices. Put both
tuples into the orthogonal direct sum by padding with zeros. The extra
independent normal coordinates do not change \(J\).

For \(t>0\) a model for \(t^2 H_k\) in \(\R^k\) is
\(a_i=t(e_i-\1/k)\). Its largest score is
\(t(\max_i Z_i-\sum_i Z_i/k)-t^2c_k/2\), whence
\begin{equation}\label{eq:model}
 \gram(A)=t^2 H_k\quad\Longrightarrow\quad J(A)=t b_k-t^2 c_k/2 .
\end{equation}
If the tuple is also centroidal, direct integration over its cells
gives \(J(A)=\tfrac12\sum_i p_i\nm{a_i}^2=t^2 c_k/2\). Thus
\(t=b_k/c_k\) and \(2J(A)=q_k\). This identifies the scale in
Section~\ref{sec:recover}. Conversely the Gram form with positive
scale has rank \(k-1\) on the sum-zero subspace, so it gives affine
independence. Together with Lemmas~\ref{lem:deriv} and~\ref{lem:gain}
this proves Theorem~\ref{th:faces}. Positivity of \(b_k\) follows also
by comparing the maximum with the average of the coordinates.

\subsection{Existence and loss of sites}

Here is a compactness argument that will also handle near minimizers.
Adjoin a point at infinity to each site space. For \(m\ge1\) replace
each score \(S_i\) by \(\max(-m,S_i)\), setting it equal to \(-m\) at
infinity. For each fixed \(x\) this is continuous in the site, since
\(S_i(x)=\nm{x}^2/2-\nm{x-a_i}^2/2\). The expected maximum \(J_m\)
is continuous on the compact product by the envelope \(m+\nm{x}^2/2\).
On finite tuples \(J_m\downarrow J\) by dominated convergence.

For each \(m\) the closed set
\[
 \{A:\ J_m(A)\ge J(B)\text{ for every finite tuple }B\}
\]
contains a maximizer of \(J_m\). These sets are nested, so take a point
of their intersection. Replacing infinite sites by arbitrary finite sites
can only increase \(J_m\). Letting \(m\to\infty\) gives a maximizer of
\(J\), hence a minimizer of \(\cL\).

In positive dimension every tuple in this intersection is already
finite. Otherwise fill the infinite sites to create a duplicate, using
\(k\ge2\), contradicting the single-site improvement in
Section~\ref{sec:push}. If a sequence approaches the maximum of \(J\),
pass to a subsequence converging in the compact product. For each
fixed \(m\), continuity of \(J_m\) puts the limit in the same closed
set. Thus the subsequence converges in the original product to an
optimal tuple.

\subsection{Proof of Theorems \ref{th:main} and \ref{th:dimension}}

In positive dimension a pairwise local minimum is distinct and
centroidal. Its affine hull contains the origin since
\(\sum_i p_i a_i=0\). If the affine dimension is less than \(d\), a
unit vector perpendicular to all sites exists, so the tuple passes
the two-site tests. Theorem~\ref{th:faces} implies affine dimension
\(k-1\). This proves the dimension assertion, including the immediate
case \(d=0\).

If \(d\ge k-1\), such a minimum is therefore affinely independent.
Theorem~\ref{th:faces} gives its Gram matrix and~\eqref{eq:model} gives
its value. Since a global minimum exists and is a pairwise local
minimum, every tuple of this value is global. The implications from
global to local to pairwise local are immediate. This proves the first
theorem, including the orbit assertion by orthogonal alignment.

In any dimension the span of the \(k\) sites has dimension at most
\(k\). Map it isometrically into \(\R^k\), preserving the Gram matrix
and \(J\). The first theorem there proves the universal bound and
its equality case. Below \(k-1\) the equality Gram matrix is impossible.
In fact, if \(d<k-1\), padding an optimal tuple with a zero coordinate
preserves \(2J=d-\cL\) and gives affine dimension at most \(d\). Every
optimum in dimension \(d+1\) has larger affine dimension. The best
explained variance therefore increases strictly.

Finally, if~\eqref{eq:stability} failed for some \(\eps>0\), choose
tuples with \(\delta\downarrow0\) violating the conclusion, possibly
in different dimensions. After the same compression to \(\R^k\) their
\(J\)'s tend to \(q_k/2\). The preceding compactness argument gives a
subsequence converging to an optimum in \(\R^k\). Continuity of Gram
entries and the first theorem give a contradiction.
\hfill\(\square\)

\section{Several fits on the same sample}\label{sec:joint}

For two sites Theorem~\ref{th:main} leaves a sphere of choices.
Every pair $\pm a v$, where $a=\sqrt{2/\pi}$ and $\|v\|=1$,
has the optimal population distortion. Indeed $a=\E|G|$ for
$G\sim N(0,1)$, and $b_2=a/\sqrt2$ by taking the difference of
two independent normals. Thus $q_2=a^2$. Rotating this pair from
one direction to another costs nothing in population distortion.
How far must we travel if we also want to keep the improvement
obtained by choosing the orientation on a sample?

Let $\mathbf X$ have $n$ independent $N(0,I_d)$ rows $X_l^\top$.
Throughout the sample problem $d\to\infty$ and $n/d\to\infty$.
Set $u=\sqrt{d/n}$ and
\begin{equation}\label{eq:H}
 H_n(v)=\frac{n^{-1}\sum_{l=1}^n|X_l^\top v|-a}{u}.
\end{equation}
The empirical reduction in mean squared distance from replacing the
origin by $\pm av$ is exactly $a^2+2auH_n(v)$. The score thus measures
the orientation-dependent part of the training gain. Maximizing a single
score is also the one-component maximum-projection $L^1$ principal
component problem. Its binary formulation
$\max_{\|v\|=1}\|\mathbf Xv\|_1=\max_{\sigma\in\{-1,1\}^n}
\|\mathbf X^\top\sigma\|$ follows by maximizing the bilinear form in
either order \citep[Proposition~1]{lone}. We will constrain the inner
products of several directions at once.

\subsection{A region defined by finite matrices}\label{sec:region}

Write
\[
 K(q)=\frac2\pi\arcsin q,\qquad D(q)=\sqrt{K'(q)},\qquad
 M=\int_0^1D(q)\,\dd q.
\]
For jointly Gaussian standard normals with correlation $q$, the correlation of
their signs is $K(q)$. A uniform angle in their two-dimensional
Gaussian representation falls in the two sectors of disagreement
with probability $\arccos(q)/\pi$. The identity extends to the
endpoints by continuity. The singularity of $D$ at one is integrable.

Fix the list size $m$. For any positive integers $N,r$ take real
$r\times m$ matrices $R_0,\ldots,R_{N-1}$ and
$S_0,\ldots,S_{N-1}$. Put $R_N=0$ and impose
\begin{equation}\label{eq:blocks}
 Q_i=\sum_{j<i}R_j^\top R_j,\quad
 \diag Q_N=\1,\quad
 S_i^\top S_i=K[Q_{i+1}]-K[Q_i]\quad(0\le i<N).
\end{equation}
Brackets apply a scalar function entrywise. Each new feature $S_i$
can be paired with the \emph{next} output block. The data are
\begin{equation}\label{eq:output}
 \left(Q_N,\ y=\diag\sum_{i=0}^{N-1}R_{i+1}^\top S_i\right).
\end{equation}
Use $\mathcal R_m$ for the closure of these data after allowing
any coordinate of $y$ to be decreased. Thus $(P,z)\in\mathcal R_m$
means that for every $\eta>0$ some blocks have $|Q_{N,jk}-P_{jk}|
\le\eta$ and $y_j\ge z_j-\eta$ for all $j,k$. At each fixed size the witnesses
consist entirely of real matrices.
The block description records just the Grams needed from the height decomposition
in the tree representation of \citet[Sections~7 and 9]{aging}.
The delay in~\eqref{eq:output} will arise from observing one block
of projections before choosing the next.

\begin{theorem}[Simultaneous gains]\label{th:allfits}
For each fixed $m\ge1$, with $V=(v_1,\ldots,v_m)$ ranging over all
lists of unit directions in $\R^d$,
\[
 \sup_V\operatorname{dist}\left(
  (V^\top V,(H_n(v_j))_{j=1}^m),\mathcal R_m\right)
   \ \xrightarrow{\ \PP\ }\ 0.
\]
For every $(P,z)\in\mathcal R_m$ and every product cap tending to
infinity with cap $o(d)$, an algorithm within the cap returns a list
with $V^\top V=P$ for $d\ge m$ and
$\max_j(z_j-H_n(v_j))_+\to0$ in probability.
For fixed $P$ the set of lower targets $z$ is convex.
\end{theorem}

One product means either $\mathbf Xv$ or $\mathbf X^\top w$.
The algorithm may choose the next query using previous replies and
independent randomness. Computation between queries is unrestricted.
The first assertion allows the list to depend on every entry of
$\mathbf X$. For the second assertion the algorithm may preselect witnesses
for each target and tolerance. We place no complexity bound on finding them.
For the finitely many small dimensions where the construction does
not yet fit, one may use a fixed realization of the Gram when $d\ge m$.
All claims here concern training scores. We draw no conclusion
about the terminal score of ordinary sample Lloyd iteration.

\begin{theorem}[Angles at maximal gain]\label{th:optimalangles}
The best score $\max_{\|v\|=1}H_n(v)$ converges in probability to $M$. The fixed matrices $P$ that arise as limits in probability of Grams of lists of fixed size with all scores converging in probability to $M$ are precisely
the symmetric matrices $P$ with diagonal one, $|P_{ij}|\le1$, for
which there are signs $\sigma_i$ satisfying
\begin{equation}\label{eq:hier}
 \sigma_i\sigma_j P_{ij}=|P_{ij}|,\qquad
 |P_{ij}|\ge\min(|P_{ik}|,|P_{kj}|)\quad\text{for all }i,j,k .
\end{equation}
Every such Gram can be imposed exactly in the construction of
Theorem~\ref{th:allfits}. The exclusion holds uniformly over
full-sample choices.

There are absolute constants $\eps_0,C>0$ with the following
uniform property. Fix $0<\xi\le\eps_0$. With probability tending
to one the following holds simultaneously for every
$\xi\le\eps\le\eps_0$, every finite $m\ge2$ and every list of
$m$ unit directions with scores at least $M-\eps$. For each such
list there are signs $\sigma_i$ and a nonnegative
correlation matrix $U$ with $U_{ij}\ge\min(U_{ik},U_{kj})$ such that
\begin{equation}\label{eq:rounding}
 \max_{i,j}|\sigma_i\sigma_j v_i^\top v_j-U_{ij}|
 \le C(2+\lceil\log_2 m\rceil)\eps^{1/6}.
\end{equation}
\end{theorem}

With the signs in~\eqref{eq:hier} fixed, all the fresh-observation
disagreement probabilities form an ultrametric, with distance zero
allowed for different labels. For example, if the first partition
disagrees with each of two others on at most a tenth of fresh inputs,
those two disagree on at most a tenth as well, in the limit.

Consider three directions with inner products $0.8,0.8,0.5$.
This Gram is positive definite, with determinant $0.11$ and
positive principal minors. Yet these cannot be the limiting overlaps
of three optimal fits. In a hierarchy the two smallest similarities
agree. To make that possible here requires changing some absolute
entry by at least $0.15$, whatever signs we choose.

The estimate~\eqref{eq:rounding} includes overlaps near zero and one.
One can choose the list size after seeing the data. This
strengthening uses only the full-sample exclusion for triples.
The matching product guarantee of Theorem~\ref{th:allfits}
still concerns fixed lists. Some dependence on size is necessary,
as we show after Theorem~\ref{th:paths}. We do not claim the
optimal dependence on $m$ or $\eps$. For three directions we can
do better in the interior.

\begin{theorem}[Three fits]\label{th:threefits}
Fix a compact interval $I\subset(0,1)$. For each sufficiently small
fixed $\eps>0$, with probability tending to one the following holds
for all triples with scores at least $M-\eps$. Order the three
absolute sign correlations $|K(v_i^\top v_j)|$ as $x\ge y\ge z$.
Then
\[
 z\in I\quad\Longrightarrow\quad
 (x-z)(y-z)^2\le C_I\eps.
\]
For prescribed absolute correlations in $I$ with $y-z$ sufficiently
small, one can attain all three scores at least
$M-C'_I(x-z)(y-z)^2-o_p(1)$ within any diverging sublinear product budget.
\end{theorem}

The fresh agreement probability after the better pairwise relabeling
is $(1+|K|)/2$. Thus when $z\in I$ the two largest acute angles differ by at most
$O_I(\eps^{1/3})$, and the choice $x=y=z+t$ at interior $z$ costs order $t^3$, so the exponent cannot increase. The converse prescribes absolute correlations.
Changing the product of the three signs may preclude optimality.

\begin{theorem}[Length of good paths]\label{th:paths}
Fix $0<b<1$. Consider continuous rectifiable curves on the unit
sphere with endpoint absolute inner product at most $b$ and score
everywhere at least $M-\eps$. Let $L$ be the infimum of their
Euclidean lengths, with $\inf\varnothing=\infty$. For some
$0<c_b<C_b$ and every sufficiently small fixed $\eps>0$,
\[
 \PP\left\{\exp(c_b/\sqrt\eps)\le L\le
                   \exp(C_b/\sqrt\eps)\right\}\longrightarrow1.
\]
\end{theorem}

The infimum is measurable. For a fixed finite length cap, use
parameterizations on $[0,1]$ with Lipschitz constant at most the cap.
This family is compact by Arzel\`a--Ascoli and the constraints are
closed jointly in the sample and the curve. A minimizing sequence
with finite infimum lies under a common cap, and length is lower
semicontinuous by its partition formula. Thus a finite infimum is
attained and each sublevel event is closed.

The lower bound allows full access to the sample. The upper bound
constructs a path with suitably separated endpoints. It does not
prescribe the endpoints in advance. The order of limits matters
because the finite lists used to test a path grow as $\eps$ decreases.

\lead{Why size matters in~\eqref{eq:rounding}.}
The upper construction for Theorem~\ref{th:paths} gives orthogonal
endpoints. Thus for an absolute $C_*>0$ and each sufficiently
small fixed $\eps>0$, with probability tending to one the following
holds for every $\rho>0$ and integer $m$ satisfying
$m\rho>\exp(C_*/\sqrt\eps)$. There is a list of $m+1$ directions
of score at least $M-\eps$ for which every choice of signs and
hierarchy in~\eqref{eq:rounding} has error at least
$1/2-\rho^2/4$.
Indeed, sample the curve at $m+1$ points including its endpoints,
with successive distances at most $\rho$. The adjacent absolute
inner products are at least $1-\rho^2/2$. At error $\theta$ all
adjacent entries of $U$ are therefore at least $1-\rho^2/2-\theta$.
The minimum inequality propagates this bound to the endpoint
entry, which is at most $\theta$ by orthogonality. In particular,
no estimate tending to zero with $\eps$ alone can hold for all
list sizes.

\subsection{Relation to overlap geometry}

Ultrametricity has a long history in spin glasses.
\citet{panultra} proves it for arrays of replicas under the
Ghirlanda--Guerra identities. A signed hierarchical description for
the zero-field Gibbs array appears in \citet[Theorem~1.2]{signedal}.
For near-ground states see \citet[Theorem~4]{acpairs} on pairs and
\citet[Theorem~4 and Remark~6]{subag} on branching collections
constructed on increasing spheres. Branching restrictions also
enter algorithmic lower bounds \citep{hs}. Here the directions lie
on a single sphere. The uniform quantifier tests even exceptional
lists selected after the entire sample has been seen. A description
of the overlap distribution of randomly drawn replicas alone would
leave those lists uncontrolled.

At proportional sample size, the relation between exceptional
projections and algorithms is studied by \citet{mz,mze} and
\citet{hss}. Our limit isolates the centered gain on the smaller
scale $\sqrt{d/n}$ as the sample ratio diverges. The computational
restriction here concerns only matrix products. In the scalar case
the formula for $M$ has a smooth analogue in the spherical
ground-state formula of \citet[Theorem~1 and Proposition~2]{chensen}.
We give the comparison and the matching construction directly,
including the endpoint singularity of $K'$.

\section{The equality case for blocks}\label{sec:blockproof}

We first derive Theorem~\ref{th:optimalangles} from the region
description. Only the final passage to the sample uses
Theorem~\ref{th:allfits}. A prefix estimate of
\citet[Section~13.2, Lemma~13.4 and Theorem~13.5]{aging}
gives a product inequality for cubic trees with nonnegative
inner products at each height. For the arcsine kernel we will
recover the signed overlap at every height from one diagonal
mass and the terminal overlap. This gives the minimum in
\eqref{eq:hier}.

\subsection{A deficit for one column}

Fix a column and denote its vectors in~\eqref{eq:blocks} by $r_i,s_i$.
Write $X_i=\sum_{j<i}\|r_j\|^2$, $x_i=X_{i+1}-X_i$, and
$\omega=1/D$ on $[0,1)$ with $\omega(1)=0$. Let $g$ be the score
in~\eqref{eq:output}. Then
\begin{equation}\label{eq:blockdef}
 D(0)\left(x_0+\sum_{i<N}\|r_{i+1}-\omega(X_{i+1})s_i\|^2
                 +\frac1{32}\sum_{i<N}x_i^3\right)
       \le 2(M-g).
\end{equation}
To see this, for $0\le p<q<1$ use
$D(q)^4(1-q^2)=D(p)^4(1-p^2)=(2/\pi)^2$. Thus
\[
 D(q)^4(q-p)^2\le D(q)^4-D(p)^4
       \le 4D(q)^3(D(q)-D(p)).
\]
Applying this bound on the upper half of a step gives
\[
 D(p)(q-p)+D(0)(q-p)^3/32 \le \int_p^q D,\qquad
 \omega(q)(K(q)-K(p))\le\int_p^q D.
\]
The second inequality uses $K'=D^2$ and $\omega(q)D(v)\le1$ for $v<q$.
Both hold at $q=1$ by limits, taking the first term on an empty
step to be zero. For each $i$ with $X_{i+1}<1$, expanding a square gives
\begin{align*}
 2\ip{r_{i+1}}{s_i}+D(X_{i+1})\|r_{i+1}-\omega(X_{i+1})s_i\|^2
 &=D(X_{i+1})x_{i+1}\\
 &\quad+\omega(X_{i+1})\|s_i\|^2,
\end{align*}
where $x_N=0$. At a saturated prefix both sides vanish with the
empty-step convention. Sum the inequalities, using the two integral
bounds for the respective terms. The omitted first term on the right
is $D(0)x_0$. This proves~\eqref{eq:blockdef}.

\subsection{A discrete clipping law}

For a second column use primes on the vectors and write $U_i$
for its mass. Put $Y_i=\sum_{j<i}\ip{r_j}{r'_j}$,
$\Delta Y_i=Y_{i+1}-Y_i$, and $Y_{N+1}=Y_N$. Fix $0<h\le1$.
Assume the terminal Gram is within $h$ entrywise of a symmetric
matrix $P$ with diagonal one and $|P_{ij}|\le1$, and each score
is at least $M-D(0)h^6/64$. By~\eqref{eq:blockdef} every mass
increment is at most $h^2$, so $|\Delta Y_i|\le h$. We claim
\[
 \Delta Y_{i+1}
 =\omega(X_{i+1})\omega(U_{i+1})\big(K(Y_{i+1})-K(Y_i)\big)+e_i,
 \qquad |\Delta Y_0|+\sum_{i<N}|e_i|\le h^3.
\]
Indeed, put $t=h^3/4$. For each column~\eqref{eq:blockdef}
bounds the norm of its first block by $t$. It also bounds by $t$
the direct-sum norm of the errors from replacing $r_{i+1}$ by its
weighted feature $\omega(X_{i+1})s_i$ for all $i<N$. The original
list has norm at most one, so the replacements have norm at most
$1+t\le2$. Replace one column at a time in the pairing. By
Cauchy--Schwarz over the heights the total cost including the
initial block is at most $t^2+t+2t\le h^3$. Now use~\eqref{eq:blocks}.

Set $X=X_{i+1}$, $U=U_{i+1}$, $B=\max(|Y_i|,|Y_{i+1}|)$.
Both prefix Grams give $B^2\le XU$. For $B<1$ put
$\rho_i=\omega(X)\omega(U)K'(B)$ and otherwise put $\rho_i=1$.
When $B=1$ both masses are one, so the weighted term vanishes.
The mean value theorem gives
\[
 |\Delta Y_{i+1}|\le\rho_i|\Delta Y_i|+|e_i|,\qquad
 0\le\rho_i\le1,\qquad (X-B)^2\le4(1-\rho_i).
\]
For the last two claims put $F=(1-B^2)^2-(1-X^2)(1-U^2)$.
Then
\[
 X^2F=(X^2-B^2)^2+(1-X^2)(X^2U^2-B^4).
\]
In particular $F\ge(X-B)^2$ also when $X=0$. For $B<1$
we have $F=(1-B^2)^2(1-\rho_i^4)$, which proves the claims.

Charge step $i$ its absolute variation if
$\big||Y_{i+1}|-X_{i+1}\big|>2h$, and zero otherwise.
The total charged variation $W$ satisfies
\[
 W\le \frac4{h^2}\sum_{i<N}(1-\rho_i)|\Delta Y_i|
 \le \frac4{h^2}\left(|\Delta Y_0|+\sum_{i<N}|e_i|\right)\le4h.
\]
The first inequality uses $B-|Y_{i+1}|\le h$.
The second sums the recurrence, including the final zero increment.

Here are the details of recovering the sign. At any prefix $i$,
the last uncharged step, or the empty prefix, gives
$|Y_i|\le X_i+2h+W$. If every step from $i$ through $j-1$ is
charged, then $|Y_j-Y_i|\le W$. Otherwise the first and last
uncharged steps there give
\[
 |Y_i|\ge X_i-3h-W,\qquad |Y_j|\ge X_i-2h-W .
\]
In the first inequality we paid at most $h$ for the first uncharged
step itself. Hence $|Y_i|\le |Y_j|+4h+2W$ for all $j\ge i$, and
$\big||Y_i|-\min(X_i,|Y_N|)\big|\le4h+2W$.
If $|Y_i|>5h+2W$ every subsequent magnitude exceeds $h$, so no
sign change is possible. Otherwise $|Y_i|+\min(X_i,|Y_N|)$
is at most $2(5h+2W)+4h+2W$. In either case
\begin{equation}\label{eq:clipped}
 |Y_i-\max(-X_i,\min(X_i,Y_N))|\le16h+6W\le40h .
\end{equation}
This holds also with $U_i$ in place of $X_i$. Clipping is
$1$-Lipschitz in $Y_N$, so using the corresponding entry of $P$
in its place costs at most another $h$.

\subsection{A pivot and its two neighbors}

Set $e=41h$. For a label $k$ and $0<t\le1$ stop at the first
prefix Gram $G$ with $X=G_{kk}\ge t$. Then $|X-t|\le e$.
Write $s_{ij}=\operatorname{sgn}(P_{ij})$, taking the sign at zero
to be one. By~\eqref{eq:clipped}, for every ordered pair
\[
 |G_{ij}-s_{ij}\min(G_{ii},|P_{ij}|)|\le e .
\]
Put $z=\min(|P_{ik}|,|P_{kj}|)$. If $z>12e$, choose $t=z-4e$.
Write $s=s_{ik}$ and $u=s_{kj}$. Since $X\le z-3e$, the row
of $k$ puts both $sG_{ik}$ and $uG_{kj}$ within $e$ of $X$.
Reading the same entries in the opposite order gives
$G_{ii},G_{jj}\le X+2e$, since both terminal magnitudes exceed
$X+2e$. Test positive semidefiniteness on $2e_k-se_i-ue_j$ to obtain
\[
 4sG_{ik}+4uG_{kj}\le4X+G_{ii}+G_{jj}+2suG_{ij}.
\]
Hence $suG_{ij}\ge X-6e\ge z-11e$. Clipping once more gives
$su s_{ij}\min(G_{ii},|P_{ij}|)\ge z-12e>0$. Thus for
$\eta=12e$ we have
\begin{equation}\label{eq:pivot}
 |P_{ij}|\ge z-\eta,\qquad z>\eta\ \Longrightarrow\
 s_{ij}=s_{ik}s_{kj}.
\end{equation}
The first inequality is automatic for $z\le\eta$.

When $(P,M\1)\in\mathcal R_m$ we can use arbitrarily small $h$.
This proves the minimum inequality and makes nonzero overlap an
equivalence relation. Orient each label relative to a representative
of its class. The sign identity gives~\eqref{eq:hier} throughout.

\subsection{Rounding the entire list}

Give each edge $ij$ weight $|P_{ij}|$. Let $B_{ij}$ be the largest
possible minimum edge weight on a walk from $i$ to $j$, with
$B_{ii}=1$. Thus $1-B$ is the single-linkage dissimilarity for
$1-|P|$, with both operations entrywise. For metric inputs the
logarithmic error estimate is given by
\citet[Theorem~4 and Appendix~B.2]{cms}. The example following
Theorem~\ref{th:optimalangles} violates the ordinary triangle
inequality for $1-|P|$, but the same chain argument only
needs~\eqref{eq:pivot}.

Concatenation gives the minimum inequality for $B$.
Loops can be removed, so at most $m$ edges suffice. Write
$L=\lceil\log_2 m\rceil$ and pad a maximizing walk with self-loops
to $2^L$ edges. Bisect recursively. By~\eqref{eq:pivot} we lose at
most $\eta$ per level in passing from the minima on the halves to
the direct edge. Hence
\[
 |P_{ij}|\le B_{ij}\le |P_{ij}|+L\eta .
\]
Set $\theta=(L+2)\eta$. If $\theta\ge1$ use the identity matrix.
Otherwise retain the entries of $B$ exceeding $\theta$ and set the
others to zero. The resulting matrix $U$ still satisfies the minimum
inequality and has diagonal one. It is positive semidefinite, since
for each $0<t\le1$ the matrix of indicators of $U_{ij}\ge t$ is a
sum of outer products of class indicators. Integrating gives $U$.
Inside each retained class all direct magnitudes exceed $2\eta$,
so~\eqref{eq:pivot} again gives consistent signs by using a single
representative. On the deleted pairs $|P_{ij}|\le\theta$.
The entrywise error after alignment is therefore at most $\theta$.

For the sample conclusion put $h(x)=(192x/D(0))^{1/6}$,
$\eps_0=D(0)/192$ and $\delta=\min(\xi,h(\xi)/2)$.
Use Theorem~\ref{th:allfits} only at list size three. With
probability tending to one every triple is within $\delta$ of
the region in maximum norm. Now choose $\xi\le\eps\le\eps_0$
and any finite list of directions with scores at least $M-\eps$.
For each triple choose finite blocks with another $\delta$ of
slack. With $h=h(\eps)\le1$, the terminal Gram error is at most
$2\delta\le h$ and each deficit at most
$\eps+2\delta\le D(0)h^6/64$. Thus~\eqref{eq:pivot} holds
throughout the list. The blocks need not agree between triples,
since the pivot test concerns only the observed Gram entries.
The deterministic rounding argument now gives~\eqref{eq:rounding}
with $C=492(192/D(0))^{1/6}$.

\subsection{A construction with one coordinate per class}

Take $P$ as in~\eqref{eq:hier}, set $h=1/N$, $t_i=ih$, and define
$C_i(j)=\{k:|P_{jk}|\ge t_{i+1}\}$ for $0\le i\le N$.
These are nested classes, with $C_N(j)=\varnothing$.
Use orthonormal coordinates $e_C$ indexed by all subsets of the
labels. In column $j$ put, for $0\le i<N$,
\[
 r_i=\sigma_j\sqrt h\,e_{C_i(j)},\qquad
 s_i=\sigma_j\sqrt{K(t_{i+1})-K(t_i)}\,e_{C_i(j)} .
\]
Two labels share a coordinate exactly until the threshold exceeds
their absolute overlap. Hence their prefix entry grows with its
prescribed sign in steps of $h$ until it stops. Oddness of $K$
gives exactly~\eqref{eq:blocks}, and the final Gram error is at most
$h$ entrywise.

When the class persists, the score term is
$\sqrt{h(K(t_{i+1})-K(t_i))}$, at least
$\int_{t_i}^{t_{i+1}}D$ by Cauchy--Schwarz. Otherwise the term is zero,
costing at most $\sqrt h$ by the same inequality. Each change,
including termination, reduces the class size. Thus every score is
at least $M-m\sqrt h$. This proves the converse even with repeated
or antipodal directions.

We have proved that $(P,M\1)\in\mathcal R_m$ is equivalent to the
conditions of Theorem~\ref{th:optimalangles}. For $m=1$ this gives
the ceiling and its attainability. For general fixed $m$ the uniform
distance assertion of Theorem~\ref{th:allfits} and compactness of
correlation matrices exclude lists a fixed distance from these
hierarchies with scores tending to $M$. The converse uses the exact
Gram conclusion of the same theorem.

\section{Realizing finite blocks on the sample}\label{sec:realize}

We prove the algorithmic half of Theorem~\ref{th:allfits} first.
All block sizes in this section are fixed before the dimension limit.
There is no required rate of divergence for the query cap.

\subsection{A modulus for the score}

For every fixed $0<\rho\le1$, with probability tending to one,
\begin{equation}\label{eq:mod}
 \sup_v|H_n(v)|\le C,\qquad
 \sup_{\|v-w\|\le\rho}|H_n(v)-H_n(w)|
 \le C\rho\sqrt{\log(e/\rho)}
\end{equation}
on the unit sphere. To see this, take a standard Gaussian row $G$
and unit vectors $v,w$. The increment
$Y=|G^\top v|-|G^\top w|$ has a symmetric law by exchangeability
of the projections. Thus
\[
 \E e^{tY}=\E\cosh(tY)\le \E\cosh(tG^\top(v-w))
                  =e^{t^2\|v-w\|^2/2}.
\]
For a single centered absolute projection, Jensen's inequality
allows us to replace its mean in the exponential by an independent
copy. The same argument gives the bound $e^{t^2}$.
For $A\ge0$, independence and the factor $1/\sqrt{nd}$ in~\eqref{eq:H} give
\[
 \PP\{|H_n(v)-H_n(w)|\ge rA\}\le2e^{-A^2d/2}
 \quad(\|v-w\|\le r,\ r>0),\qquad
 \PP\{|H_n(v)|\ge A\}\le2e^{-A^2d/4}.
\]

Take $L\ge1$ with $3/\rho\le e^{L^2}$. At level $j\ge0$ take
an internal net of radius $r_j=\rho 2^{-j}$. By disjoint-ball
packing its size can be bounded by $(3/r_j)^d\le e^{d(L^2+j)}$.
Test all pairs within $3r_j$ between levels $j$ and $j+1$, and
also within level zero. Use threshold $12r_j(L+j)$.
Each test of a whole pair of levels fails with probability at most
\[
 2\exp\{d(2L^2+2j+1-8(L+j)^2)\}\le2e^{-dL^2}2^{-j}.
\]
The total failure probability is at most $6e^{-dL^2}$.
Following nearest net points to a direction and using continuity
costs at most $\sum_{j\ge0}12r_j(L+j)=24\rho(L+1)$.
Two such chains and the coarsest comparison give $108\rho L$.
Set $L=2\sqrt{\log(e/\rho)}$ for the second bound in~\eqref{eq:mod}.
At $\rho=1$, $L\ge2$, testing the coarsest net at threshold $4L$
also gives $\sup_v|H_n(v)|\le112L$ outside probability
$8e^{-dL^2}$. In particular $C=224$ works in both bounds.

\subsection{Conditional sign predictions}\label{sec:prediction}

Let $g_i$, $0\le i<N$, be independent standard Gaussian rows of
length $r$. For the blocks in~\eqref{eq:blocks} define the row vectors
\[
 L=\sum_{i<N}g_iR_i,\qquad
 p_i=\E[\operatorname{sign} L\mid g_0,\ldots,g_{i-1}],\qquad p_0=0.
\]
The sign convention at zero is immaterial. Sharing the first $i$
rows in two independent completions gives
$\E[p_i^\top p_i]=K[Q_i]$. Conditional expectation is an orthogonal
projection, so the prediction differences are orthogonal across
heights and the Gram of $p_{i+1}-p_i$ is $S_i^\top S_i$.

More generally, $0\preceq Q\preceq Q'$ with diagonal bounded by one
implies $K[Q]\preceq K[Q']$. Take independent Gaussian rows of
covariances $Q$, $Q'-Q$ and $\diag(1-Q'_{jj})$. Predict the signs
of their sum given the first row and then the first two. The same
identity proves the claim. The projection of the first prediction
onto the linear span of the first row's coordinates is $a$ times
that row. Indeed, for jointly normal $B,C$ with $\E B^2=1$ and
zero means, $\E[C\operatorname{sign} B]=a\E[CB]$ by regression.
This also proves $K[Q]\succeq a^2Q$. Both assertions allow singular
covariances.

For each $i<N-1$, choose a row $f_i$ of $r$ orthonormal random
variables such that $p_{i+1}-p_i=f_i S_i$.
The isometry from the columns of $S_i$ to the corresponding
differences exists by equality of Grams. Extend it on a perpendicular
basis using fresh independent centered random signs. Its values on
the standard basis give $f_i$. These rows of functions are mutually
orthogonal in $L^2$. In particular
$\E[f_i^\top\operatorname{sign} L]=S_i$.
Each $f_i$ uses only rows through $i$ and auxiliary randomness.
For fixed blocks the functions are bounded. For a partial sum $s$ and remaining
variance $t>0$ the conditional sign mean is $2\Phi_{\rm N}(s/\sqrt t)-1$,
where $\Phi_{\rm N}$ is the standard normal distribution function.
At $t=0$ the mean is $\operatorname{sign}s$. Thus the only
possible discontinuities are on finitely many Gaussian-null hyperplanes.

\subsection{An algorithm using both sides of the matrix}

Take an orthonormal $d\times r$ frame $V_0$ independent of
$\mathbf X$. For $i=0,\ldots,N-2$ do the following.
\begin{enumerate}
\item Query $\mathbf X V_i$. Apply $f_i$ row by row to the
forward answers through this block and fresh independent signs.
Divide by $\sqrt n$, project off all preceding left frames and
orthonormalize by taking the polar factor. Call this frame $Y_i$.
\item Query $\mathbf X^\top Y_i$. Project off $V_0,\ldots,V_i$
and take the polar factor to obtain $V_{i+1}$.
\end{enumerate}
Use ordered orthonormal completion on rank failure.
Return $V=\sum_{i<N}V_i R_i$. The cost is $2r(N-1)$ products
and $V^\top V=Q_N$. It suffices to work in dimensions large enough
for all the frames.

Conditional on the transcript, the unexposed matrix between the
two orthogonal complements is standard Gaussian in orthonormal
coordinates. This holds initially. At each query condition also on
all newly used independent randomness. The new frame is then fixed
and splitting the residual Gaussian into its requested block and
the perpendicular block leaves independent standard Gaussians by
orthogonal invariance. All other components of the answer are known
from the transcript. This proves the assertion by induction.

Append the final forward block for analysis only. On an extension
of the probability space there are independent $n\times r$ standard
Gaussian arrays $G_i$ such that
\begin{equation}\label{eq:expose}
 \mathbf X V_0=G_0,\qquad
 \mathbf X V_{i+1}=G_{i+1}+\sqrt d\,Y_i+o_p(\sqrt d)
\end{equation}
in Frobenius norm. Indeed the transpose residual in the second step
has independent normal coordinates on a complement of codimension
$(i+1)r$. Its Gram divided by $d$ tends to $I_r$ by the law of
large numbers. Its polar factor therefore has pairing
$\sqrt d(I_r+o_p(1))$ with the residual. All earlier transpose
answers lie in the span of the preceding right frames. The fresh
forward Gaussian lives on the left complement and can be completed
to $G_{i+1}$ by adding an independent Gaussian projection of norm
$O_p(1)$. This proves~\eqref{eq:expose}.

Write $F_i$ for the array obtained by applying $f_i$ to the independent
rows of the $G$ arrays with the same auxiliary signs. We claim that
$\|Y_i-F_i/\sqrt n\|_F=o_p(1)$. By~\eqref{eq:expose}, the
change in the inputs has root mean square per row $O_p(u)$. Outside
a large compact set and in small neighborhoods of the exceptional
hyperplanes the fraction of ideal inputs can be made arbitrarily
small by the law of large numbers. On the remaining set use uniform
continuity, excluding the vanishing fraction with large changes.
Boundedness controls all excluded rows. The mutual Gram of the
ideal scaled arrays tends to identity. Induction over the finitely
many projections and polar normalizations gives the claim and shows
that exceptional completions have vanishing probability.

For each column the output projections thus have the form
$G+uB$, where $G$ is the corresponding column of $\sum G_iR_i$
and $B$ differs from the same column of $\sum_{i<N-1}F_i R_{i+1}$
by $o_p(1)$ in root mean square. The entries of $G$ are independent
standard normals. Their mean absolute value contributes
$O_p(d^{-1/2})$ after centering and division by $u$.
For the change of absolute value use
\[
 \big||s+ut|-|s|-ut\operatorname{sign}s\big|
     \le 2u|t|\1_{\{|s|\le u|t|\}}.
\]
The marked fraction tends to zero by first bounding it by the
fraction in a fixed Gaussian strip $|G|\le\eta$ plus
$u^2\|B\|^2/(n\eta^2)$, then sending $\eta$ to zero. Cauchy--Schwarz
bounds the normalized remainder by twice the root mean square of
$B$ times the square root of that fraction.
The linear term converges by the law of large numbers and the
identity for $f_i$ to the corresponding entry of~\eqref{eq:output}.

\lead{Prescribing the Gram.}
For $(P,z)\in\mathcal R_m$, select finite witnesses at tolerances
$1/k$. At each fixed $k$ their costs are finite, and the probability
of an additional score error exceeding $1/k$ tends to zero. Increase
$k$ in stages so that the cost stays within the given cap and the
failure probability is at most $1/k$. The resulting Gram $G=V^\top V$
tends to $P$. Factor $V=W G^{1/2}$ with $W^\top W=I_m$, extending
the isometry on the range by ordered coordinate completion.
Return $WP^{1/2}$. This is measurable, handles coincident directions
and needs no new queries. Continuity of the positive square root
and~\eqref{eq:mod} give $o_p(1)$ loss. This proves the second
assertion of Theorem~\ref{th:allfits}.

\section{An upper bound with full sample access}\label{sec:allfits}

The matrix comparison follows \citet[Section~2, Theorem~5 and Lemma~1]{pantala}.
To control the probability of a large score we take a fractional
moment of the partition sum. For the scalar form of Guerra's
interpolation with this modification see \citet{talmoment} and
\citet[Appendix~B.3, particularly Lemma~B.7]{peimoment}.
The finite problem below is a grid version of the matrix Crisanti--Sommers functional of \citet[Theorems~2 and~3]{kovector}, normalized relative to a fixed Gram. For vector ground states and properties of minimizers see \citet[Theorems~6 and~13, Proposition~14]{azvector}, and for broader classes of matrix covariances see \citet[Theorem~1.1]{sphvec}. The existence of a variational formula alone leaves a computational question. Can one attain its value, simultaneously in all coordinates, with few products? We prove that the largest jump of a grid optimum vanishes, using the concavity of $1/K'$ even at negative overlaps. This turns the optimizing path into a sequence of attainable blocks. We use only the upper comparison and prove it here, so we need no assumption of smoothness at overlap one from a general free energy theorem.

\subsection{Gaussian replacement}\label{sec:replace}

Fix positive weights $\pi_i$. Write $R=V^\top V'$ for the
cross matrix of two lists. In any nonempty prescribed Gram window
take an internal $\tau$-net $\mathcal N$ in the maximum of the
column distances, $0<\tau\le1$. The same packing argument in
the product norm gives size at most $(3/\tau)^{md}$.
By~\eqref{eq:mod}, with probability tending to one the weighted
score of every list differs from that of its nearest net point by
at most $C\|\pi\|_1\tau\sqrt{\log(e/\tau)}$. We will bound the
upper tail on this finite net directly.

A single centered row of weighted absolute projections has covariance
\[
 \Xi(R)=\sum_{i,j}\pi_i\pi_j\chi(R_{ij}),\qquad
 \chi(q)=\cov(|G|,|G'|),\qquad\chi'=K .
\]

Here $G,G'$ are jointly Gaussian standard normals of correlation $q$. Write
$G'=qG+\sqrt{1-q^2}\,Y$ for an independent standard normal $Y$.
For fixed $b$, integration by parts in the standard normal density
$\phi$ gives
\[
 \E\big[|G|\,|qG+b|\big]
 = 2\phi(0)|b|+q\,\E[\operatorname{sign}G\operatorname{sign}(qG+b)].
\]
Indeed split at zero and at any isolated zero of $qx+b$, and use
$x\phi(x)=-\phi'(x)$. Only the boundary at zero contributes.
Average with $b=\sqrt{1-q^2}\,Y$ and use the sign identity to obtain
\[
 \chi(q)=\tfrac2\pi(\sqrt{1-q^2}+q\arcsin q-1).
\]
Differentiation gives $\chi'=K$ in the interior, with the
corresponding one-sided slopes at the endpoints. In particular
$\Xi$ is convex entry by entry.

Let $F(V)=d\sum_i\pi_i H_n(v_i)$, so $F$ is a sum of $n$
independent centered rows multiplied by $u$. Let $Z$ be the
corresponding sum with Gaussian rows of the same covariance,
so $\cov(Z(V),Z(V'))=d\,\Xi(R)$. For fixed $0<\lambda<\beta_{\rm cmp}$
write $\beta'=\beta_{\rm cmp}$, $p=\lambda/\beta'$ and set
\[
 \Phi(f)=\lambda^{-1}\log\E\left[\Big(\sum_{V\in\mathcal N}
                  e^{\beta' f(V)}\Big)^p\right] .
\]
Then $\Phi(F)\le\Phi(Z)+O_{\pi,\lambda,\beta'}(du)$ uniformly in
the net. This comparison uses the same positive rate $\lambda$
that will start the Gaussian recursion.

To prove it, condition on the other rows in a one-row replacement.
Normalize their exponential weights to sum to one and denote
the resulting average by brackets. Inserting a row $y$ multiplies
the integrand by $(1+h)^p$, where $h=\langle e^{t y}-1\rangle$,
$t=\beta' u$. Put $D=\langle e^{4|y|}\rangle$. For $0<t\le1$, the scalar
exponential remainders give
\[
 |h|\le tD,\qquad |h-t\langle y\rangle|\le t^2 D,\qquad
 |h-t\langle y\rangle-\tfrac12t^2\langle y^2\rangle|\le t^3 D.
\]
For $h>-1$ and $0<p\le1$ the error after the quadratic Taylor
polynomial of $(1+h)^p$ is at most $32|h|^3$. Use the third
derivative for $|h|\le1/2$ and $(1+h)^p\le1+|h|$ elsewhere.
Since $|h^2-t^2\langle y\rangle^2|\le 2t^3D^2$, we have
\begin{align*}
 (1+h)^p
 &=1+pt\langle y\rangle
 +\tfrac12 t^2\big(p\langle y^2\rangle
       +p(p-1)\langle y\rangle^2\big)+R,\\
 |R|&\le34t^3 D^3\le34t^3\langle e^{12|y|}\rangle.
\end{align*}
For either row law $\E e^{12|y(V)|}\le B=2e^{144\|\pi\|_1^2}$.
Indeed a single centered absolute projection has moment generating
function at most $e^{s^2}$ at $s$, by symmetrization with an
independent copy and $\big||x|-|y|\big|\le|x-y|$. Apply Jensen's
inequality in the normalized column weights. The Gaussian row has
variance at most $\|\pi\|_1^2$ by Cauchy--Schwarz.
Thus all displayed terms are integrable. Their expectations through
degree two agree by matching covariances and zero means.
Both multipliers have expectation at least one, by Jensen's
inequality first in the brackets and then in the row.
Their expectations therefore differ by a ratio of at most
$1+68Bt^3$. Integrate out the other rows, multiply the bounds
and use $nu^3=du$.

\subsection{A Gaussian comparison for a prescribed Gram}\label{sec:CScomparison}
For $m$ directions write $P$ for their Gram matrix. For the comparison and Section~\ref{sec:triangles} put
\[
 J(s)=\sin(\pi s/2),\quad w(s)=\sqrt{J'(s)},\quad H(s)=1/w(s),\quad g(s)=H'(s).
\]
The variable $s$ here is the sign correlation, so $H(K(q))=D(q)=\sqrt{K'(q)}$. Take any positive weights $\pi_i$ and denote by $[M]_\pi$ the matrix with entries $\sqrt{\pi_i\pi_j}M_{ij}$. Apply $J,K$ entrywise to matrices. Consider a piecewise smooth path $U$ from zero to $K[P]$ with entries in $[-1,1]$, increasing in positive semidefinite order. Set $Q=J[U]$, and let $A$ be positive definite with
\[
                     \dd A=\alpha\, [\dd U]_\pi
\]
for a nonnegative nondecreasing scalar $\alpha$. If a list with Gram arbitrarily close to $P$ and respective gains at least $s_i$ up to arbitrarily small tolerances occurs with probability bounded away from zero along a subsequence at each tolerance, then
\begin{equation}\label{eq:threetrial}
            2\sum_i\pi_i s_i\le
            \int\tr\{A[\dd Q]_\pi+A^{-1}[\dd U]_\pi\}.
\end{equation}
In particular we impose no order requirement on $Q$.

Use a subdivision $U_0=0,\ldots,U_l=K[P]$ and positive
nondecreasing rates $\alpha_i$, with
$A_i=A_{i-1}+\alpha_i[\Delta U_i]_\pi$. Choose
$\beta_{\rm cmp}>\alpha_l$ and $\lambda=\alpha_1$.
At tolerance $\eta>0$ use the net above on the Gram window about $P$.
Along the success subsequence, except on an event of vanishing
probability, every successful list yields a net point with
\[
 F(V)/d\ge\sum_i\pi_i(s_i-\eta)
             -C\|\pi\|_1\tau\sqrt{\log(e/\tau)} .
\]
Thus $\Phi(F)/d$ is at least the same bound up to $o(1)$, since
the logarithm of the positive lower probability divided by $\lambda d$
tends to zero. Gaussian replacement transfers this lower bound to
$\Phi(Z)/d$.

Use the Frobenius pairing $B:V$. Take independent Gaussian matrices
$B_i$, independent of $Z$, with independent rows of covariance
$\nabla\Xi(Q_i)-\nabla\Xi(Q_{i-1})$ for $Q_i=J[U_i]$. These
covariances are the increments of $U$ conjugated by $\diag(\pi_i)$.
We give the interpolation directly for positive functions of the
vector $x$ of net values. For $0\le t\le\pi/2$ the fields will
enter as
\[
     \sin t\, Z(V)+\cos t\,\sqrt d\,(\textstyle\sum_i B_i):V .
\]
Set $L_i(R)=\Xi(R)-R:\nabla\Xi(Q_i)$,
$\Theta(Q)=Q:\nabla\Xi(Q)-\Xi(Q)$ and let $D_i$ be the matrix on
the net with entries $dL_i(V^\top V')$. Thus
$D_i$ is the covariance of $Z$ less that of the first $i$ linear
fields. Entrywise convexity gives
\[
 (D_i)_{VV'}\ge-d\Theta(Q_i),\qquad
 (D_l)_{VV}\le d(-\Theta(P)+e_\eta),\qquad
 e_\eta=2\|\pi\|_1^2\eta .
\]
The diagonal estimate uses $|\chi'|\le1$ and $Q_l=P$.

\lead{The interpolation inequality.}
Write $r=\sin t\cos t$. For a positive function $f(t,x)$
at rate $a>0$, keep the three properties
\begin{equation}\label{eq:heat}
 \nabla f\ge0,\qquad \1^\top\nabla f=af,\qquad
 \partial_t f+rD:\nabla^2 f\le r a c f ,
\end{equation}
with derivatives in $x$ except where indicated. Start with
$f=\sum_V e^{\beta' x_V}$, $a=\beta'$, $D=D_l$ and
$c=\beta'd(-\Theta(P)+e_\eta)$. The diagonal Hessian gives
\eqref{eq:heat}. Two operations suffice.

First, with $D=D_i$, lower the rate from $a$ to $a'\le a$,
$a'>0$, by replacing $f$ by $f^p$ with $p=a'/a$.
Increase $c$ by $(a-a')d\Theta(Q_i)$. Indeed the extra Hessian
term is $p(p-1) f^{p-2}\nabla f\nabla f^\top$, and
$\nabla f^\top D_i\nabla f\ge-d\Theta(Q_i)a^2f^2$.

Second, for a standard normal $g$ and a fixed vector $y$ on the
net replace $f$ by $\E_g f(t,x+g\cos t\,y)$.
This replaces $D$ by $D+yy^\top$, keeping $a,c$.
Differentiation in $t$ contributes the extra term
$-r\, yy^\top:\E_g\nabla^2 f$ by one-dimensional Gaussian
integration by parts. Using $\sin t$ instead replaces $D$ by
$D-yy^\top$. These operations are justified inductively.
The function has at most exponential growth in $\|x\|$, uniformly
in $t$. Each first derivative and each spatial second derivative
is bounded in absolute value by a constant times $f$.
The power rule preserves these bounds. For a Gaussian shift,
differentiate under the integral using domination on compact sets
by $C(1+|g|)e^{C|g|}$, then use the integration by parts identity
to recover the time derivative bound. Every centered finite Gaussian
field is a sum of such independent scalar shifts, including
when its covariance is singular.

Put $\alpha_{l+1}=\beta'$. For $i=l,\ldots,1$, lower the rate
from $\alpha_{i+1}$ to $\alpha_i$ and integrate the $i$th linear
field with the cosine coefficient. This takes $D_i$ to $D_{i-1}$.
Finally integrate $Z$ with the sine coefficient. We now have
$D=0$, $a=\lambda$ and
\[
 c=d\left(\beta'e_\eta-\sum_{i=1}^l
                 \alpha_i\big(\Theta(Q_i)-\Theta(Q_{i-1})\big)\right).
\]
At $t=\pi/2$ all linear shifts vanish, so the powers multiply
to $\lambda/\beta'$ before the final Gaussian average.
Integrating~\eqref{eq:heat} at $x=0$ gives
$\Phi(Z)=\lambda^{-1}\log f(\pi/2,0)
 \le \lambda^{-1}\log f(0,0)+c/2$.

At $t=0$ use
\[
 \sqrt d\,B:V\le (d/2)\tr(C_l V^\top V)+\tfrac12\tr(B C_l^{-1}B^\top),
 \qquad B=\sum B_i,\quad C_i=[A_i]_\pi .
\]

Thus the initial log sum divided by $\beta'$ is bounded by
the maximum of the right side over $V\in\mathcal N$,
plus $\log|\mathcal N|/\beta'$. In this bound
replace $V^\top V$ by $P$ at cost at most
$(d\eta/2)\sum_{ij}|(C_l)_{ij}|$ and regard the remaining
linear field as a variable matrix. At the current rate $a$ a row $b$ contributes the exponential
of $a b^\top C^{-1} b/2$. Integrating a single independent
increment $g y$ in that row replaces $C$ by $C'=C-a yy^\top$
and multiplies the exponential by $(\det C/\det C')^{1/2}$.
Indeed the new coefficient of $-g^2/2$ in the density is
$1-a y^\top C^{-1}y=\det C'/\det C$, and completing the square
uses $C'^{-1}=C^{-1}+a C^{-1}yy^\top C^{-1}/(1-a y^\top C^{-1}y)$.
All intermediate matrices are positive definite since subtracting
$\alpha_i$ times the full row covariance from $C_i$ gives
$C_{i-1}\succ0$. The determinant ratios telescope across increments.
Each change of rate preserves the bound on the logarithm divided
by the current rate. Thus, apart from the window error and
$2\log|\mathcal N|/(d\beta')$, the bound on twice the weighted
sum is
\[
 \tr(A_l[P]_\pi)+\sum_i\left(\alpha_i^{-1}\Delta\log\det A_i
                                            -\alpha_i\Delta\Theta(Q_i)\right).
\]
Use internal nets of radius $\tau$ with size at most $(C/\tau)^{md}$ independently of the Gram window. Take dimension to infinity and window to zero at fixed $\tau$, subdivision and $\beta_{\rm cmp}$. Then let $\beta_{\rm cmp}$ tend to infinity to drop twice the normalized log cardinality divided by $\beta_{\rm cmp}$, and then take $\tau$ to zero. Summation by parts uses $\dd\Theta=\tr([Q]_\pi[\dd U]_\pi)$ and gives~\eqref{eq:threetrial} by approximation. Our trials in Section~\ref{sec:triangles} have only finitely many smooth segments. On final diagonal segments with $H$ diverging, first stop the rate at a large level and keep it constant thereafter. There $A$ is diagonal and the integrands are dominated by a constant times $1+w(s)$ in the respective diagonal variables, since the stopped entries stay bounded below and do not exceed $H(s)$. For a fixed subdivision with zero rates, first add $\xi>0$ to every rate, holding $A_0$ fixed. After obtaining the deterministic bound send $\xi\downarrow0$. At a zero rate the log term tends to $\tr(A_{i-1}^{-1}[\Delta U_i]_\pi)$.
\subsection{The finite variational problem}

Fix a positive definite correlation matrix $P$ and positive weights $\pi_i$. Work now in the original Gram variables, with no weighting in $P$. Use
\[
 \Xi(Q)=\sum_{ij}\pi_i\pi_j\chi(Q_{ij}),\quad
 U(Q)=\nabla\Xi(Q)=(\pi_i\pi_j K(Q_{ij}))_{ij},
 \qquad \Theta(Q)=Q:U(Q)-\Xi(Q),
\]
where $:$ is the Frobenius pairing and $\chi'=K$ as above. Thus $U$ is increasing in matrix order on $[0,P]$ by Section~\ref{sec:prediction}.

Choose a parameter $\beta>0$, a uniform grid of $n_0$ cells of width $\delta=1/n_0$, and a right-continuous step path $Q_s$ on $[0,1)$ increasing from $Q_0\succeq0$ to $Q_*=Q_{1-}\prec P$, constant on each cell. Put
\[
 C_s=P-sQ_s-\int_s^1 Q_v\,\dd v,\qquad D_s=C_s^{-1},\qquad
 \mathcal I(Q)=D_0:Q_0+\log\frac{\det C_0}{\det P}
            +\int_0^1\log\frac{\det C_0}{\det C_s}\,\frac{\dd s}{s^2}.
\]
Minimize
\begin{equation}\label{eq:jointCS}
        \frac1{2\beta}
       \left\{\mathcal I(Q)+\beta^2\int_0^1
                            (\Xi(P)-\Xi(Q_s))\,\dd s\right\}.
\end{equation}
The symbol $n_0$ is unrelated to the sample size. We send $n_0$ to infinity before $\beta$. The last integral is nonnegative. In fact
\begin{equation}\label{eq:CScoercive}
 \Xi(P)-\Xi(Q)\ge c_{P,\pi}\tr(P-Q).
\end{equation}
Along the second half of the line segment from $Q$ to $P$, $U$ dominates a fixed positive multiple of $\diag(\pi)P\diag(\pi)$, by $K[Q]\succeq a^2 Q$ from Section~\ref{sec:prediction}. Integrating proves the trace bound, locally uniform in the positive weights.

Here are details on the spin cost $\mathcal I$. Define the positive increasing matrix path $b(Q)$ by
\[
 b_0=D_0 Q_0 D_0,\qquad \Delta b_s=\Delta D_s/s \quad (s>0)
\]
using right minus left values for jumps. Then
\[
                  \mathcal I'(Q)[V]=\int_0^1 b_s:V_s\,\dd s .
\]
Indeed with $\bar V=\int V$, $T_sV=sV_s+\int_s^1 V$, the derivative of the log integral uses $D_s:T_sV-D_0:\bar V$. Integrate using
$\int_0^1(T_sV-\bar V)\dd s/s^2=\bar V-V_0$ and
$\int_t^1 T_sV\,\dd s/s^2=t^{-1}\int_t^1 V_s\,\dd s$.
The second derivative, writing $\|Z\|_D^2=\tr(DZDZ)$, is
\begin{align}
 \mathcal I''[V,V]&=\|\bar V\|_{D_0}^2
      +2\tr(D_0 Q_0 D_0\bar V D_0\bar V)\nonumber\\
 &\quad+\int_0^1 \big(\|T_sV\|_{D_s}^2-\|T_sV\|_{D_0}^2
                  +\|T_sV-\bar V\|_{D_0}^2\big)\,\frac{\dd s}{s^2}.
                                                        \label{eq:CSsecond}
\end{align}
This follows by one more differentiation and the first integration identity. It is positive for $V\ne0$, since $D_s\succeq D_0$, and $\bar V=0$ and $T_sV=0$ a.e. imply $V=0$ by backward substitution. In particular $\mathcal I\ge0$, by comparison to the zero path.

On the fixed grid the cost diverges at the excluded boundary. If $C_0$ stays positive definite this follows from the last cell (for one cell use $C_0=C_*$). In a degenerating direction of $C_0$ the term $D_0:Q_0$ dominates its log loss. Indeed $P-Q_0\preceq C_0/\delta$ by averaging. Thus a minimum exists. Also for any prescribed increasing positive semidefinite step path $b$ on this grid there is a feasible path with the given derivative. To see this, minimize over $\ell\succ0$, with $D_s=\ell+\int_{(0,s]}v\,\dd b_v$,
\[
       \ell:P-\log\det\ell+\ell^{-1}:b_0+
                 \int_0^1 \log\frac{\det D_s}{\det\ell}\,\frac{\dd s}{s^2}.
\]
The last two terms are nonnegative and the first two are coercive. Set $C_s=D_s^{-1}$, $Q_0=C_0 b_0 C_0$ and $\Delta Q_s=-\Delta C_s/s$ at positive dates. Stationarity in $\ell$ gives $P=C_0+Q_0+\int_0^1(C_0-C_s)\dd s/s^2=C_0+\bar Q$, hence exactly the required relation for $C_s$. This proves the assertion.

It follows that at any minimizing path of~\eqref{eq:jointCS},
\begin{equation}\label{eq:CSstationary}
                  b(Q)=\beta^2 U(Q).
\end{equation}
Otherwise take the feasible path with this prescribed derivative and move a little toward it. Strict monotonicity of the derivative of $\mathcal I$ would give a negative first variation. In particular $\|D_s\|_{\op}$ is bounded independently of grid size at fixed $\beta$. Indeed $C_*\preceq C_s\preceq C_0\preceq P$, $Q_0\preceq P$ and $D_*-D_0\preceq b_*$. For the initial value, summing the jumps gives
\[
               P=C_0+Q_0+\sum_{s>0}(1-s)\Delta Q_s.
\]
Here $Q_0=C_0 b_0 C_0$ and $\Delta Q_s=C_{s-}\Delta b_s C_s\preceq C_{s-}\Delta b_s C_{s-}$, since the difference between the right and left sides is $s\,\Delta Q_s D_s\Delta Q_s$. On a unit eigenvector $v$ of $C_0$ of eigenvalue $\lambda$ each quadratic form in the sum is at most $\|P\|_{\op}\lambda\tr\Delta b_s$, since $C_{s-}\preceq C_0$. This gives $D_0=O_{P,\pi}(1+\beta^2)$ and the same bound at the final cell. In particular at fixed $\beta$ all entries of $Q$ are uniformly separated from $\pm1$.
\subsection{Why a macroscopic jump is impossible}

Write $A_s=D_s/\beta$. The local second-order test at a minimizing path, for a symmetric matrix $T$ with either sign of a small perturbation by $T$ of one cell feasible (one sign suffices), is
\begin{equation}\label{eq:CSrep}
      \tr(A_s T A_s T)\ \ge\
         \sum_{ij}\pi_i\pi_j K'(Q_{s,ij})T_{ij}^2
                         -o(1)\|T\|_F^2 .
\end{equation}
The error is uniform over the cells at fixed $\beta$. The first variation vanishes by~\eqref{eq:CSstationary}. To see the estimate in~\eqref{eq:CSsecond}, for a cell starting at $u$ take $V$ supported there with value $T$. Then $T_sV$ is $\delta T,(u+\delta)T,0$ on the three respective portions. Also $D_s-D_0=O(s)$ uniformly, vanishing on the initial cell. The integral of the difference of the first two squares equals
\[
        \delta(\|T\|_{D_u}^2-\|T\|_{D_0}^2)
                      + O(\delta^2\log(e/\delta))\|T\|_F^2 .
\]
Indeed for $u>0$ the cell multiplier is $\delta(u+\delta)/u$, with the excess absorbed by the $O(u)$ bound. For $u=0$ both squares agree there. The integral of the last square is $(\delta-\delta^2)\|T\|_{D_0}^2$. Dividing by $\beta^2\delta$ gives~\eqref{eq:CSrep}.

In particular $A_*\succeq c_\pi I$ for all sufficiently fine grids at
each $\beta$, with $c_\pi$ independent of $\beta$. Apply~\eqref{eq:CSrep}
on the last cell increasing it by a rank-one positive matrix, and
use $\inf K'>0$.

\lead{The two endpoint tests.}
We show that the largest individual jump, counting also the step
from zero to $Q_0$, tends to zero at fixed $\beta$. This allows
many small increments in a short interval. For two adjacent cells
write $X=Q_+-Q_-\succeq0$, $U_\pm=U(Q_\pm)$, $B_\pm=A_\pm^{-1}$
and $\alpha=\beta s$ for their common boundary $s$. Stationarity
and inversion give
\begin{equation}\label{eq:CSjump}
 B_--B_+=\alpha X,\qquad A_+-A_-=\alpha(U_+-U_-),\qquad
 U_+-U_-=A_- X A_+ .
\end{equation}
For the initial step put $Q_-=0$, $Q_+=Q_0$, $\alpha=0$ and
$A_-=A_+=A_0$. The last identity then follows from the initial
stationarity equation $U(Q_0)=A_0Q_0A_0$.

At either endpoint~\eqref{eq:CSrep} holds for every
$0\preceq T\preceq cX$ with $c$ finite. Increase the earlier
cell or decrease the later one by a sufficiently small multiple of
$T$. For the artificial endpoint zero use the test on the first
cell and $K'(0)\le K'(z)$.

\lead{Choosing the test directions.}
Fix $0<v<1$ and write
\[
 Q(v)=Q_-+vX,\quad B(v)=B_--v\alpha X,\quad A(v)=B(v)^{-1},
 \quad H_{ij}(v)=\pi_i\pi_j K'(Q(v)_{ij}).
\]
The derivative $Z$ of $U(Q(v))$ has entries $H_{ij}(v)X_{ij}$.
To test with $B_\pm Z B_\pm$, take first the difference quotient
$Z_h=(U(Q(v+h))-U(Q(v)))/h$, $0<h<1-v$. Monotonicity gives
$0\preceq h Z_h\preceq U_+-U_-$. By~\eqref{eq:CSjump},
\begin{align*}
 B_+(U_+-U_-)B_+ &= X-\alpha XA_-X\preceq X,\\
 B_-(U_+-U_-)B_- &= X+\alpha XA_+X
       \preceq (1+\alpha\|A_+\|_{\op}\|X\|_{\op})X.
\end{align*}
Thus $B_\pm Z_h B_\pm$ are admissible test directions. The
constant $c$ can depend on $h$ and the grid. Let $h\downarrow0$
on that grid to obtain the tests at $B_\pm Z B_\pm$ and
$Z\succeq0$.

Suppose a jump stays bounded away from zero. The fixed-$\beta$
bounds above allow passage to a converging subsequence of the
endpoint data with $X\ne0$. Both $B_\pm$ remain positive definite,
and both $Q_\pm$ stay entrywise inside $(-1,1)$. Retain the same
symbols for the limits. For each $v$ the tests just obtained pass
to the limit with zero error.

\lead{Strict inequality in the interior.}
Set $H(-)=H(0)$ and $H(+)=H(1)$. At either endpoint the test
$T=B_\pm Z B_\pm$ gives
\[
 \sum_{ij} H_{ij}(\pm) T_{ij}^2
      \le \tr(A_\pm T A_\pm T)=T:Z=\tr(ZB_\pm ZB_\pm).
\]
Use $2T_{ij}Z_{ij}\le H_{ij}(\pm)T_{ij}^2+Z_{ij}^2/H_{ij}(\pm)$
and sum. It follows that
\[
 \tr(Z B_\pm Z B_\pm)\le\sum_{ij} Z_{ij}^2/H_{ij}(\pm).
\]
Keep $Z$ fixed and interpolate in $w$ from $0$ to $1$.
The left side is convex since the quadratic coefficient is
$\alpha^2\tr(Z X Z X)\ge0$. Each reciprocal on the right is
concave since $1/K'(x)$ is a positive multiple of $\sqrt{1-x^2}$.
At an entry with $X_{ij}\ne0$ the concavity is strict and
$Z_{ij}\ne0$. Hence
\[
 \tr(Z B(v) Z B(v)) < \sum_{ij} Z_{ij}^2/H_{ij}(v)=Z:X .
\]
Now expand $\tr(T A(v) T A(v))\ge0$ at $T=X-B(v) Z B(v)$.
This gives $\tr(X A(v) X A(v))>X:Z$.

To finish, the scalar function
\[
 g(v)= X:\big(v A_-X A(v)-U(Q(v))+U_-\big)
\]
vanishes at both ends by~\eqref{eq:CSjump}. Since
$A'=\alpha A X A$ and $A(v)=A_-+v\alpha A_-X A(v)$,
its derivative is $\tr(X A(v) X A(v))-X:Z>0$ throughout
the interior. This contradicts Rolle's theorem.

\subsection{A finite identity and attainment by blocks}

Denote the minimum in~\eqref{eq:jointCS} by $Z_{\beta,n_0}$.
In the discrete comparison conjugate its matrix $A$ by
$\diag(\sqrt{\pi_i})$ to use the variational convention for $A$.
The agreement variable in the comparison becomes the weighted
gradient $U$ after conjugation by $\diag(\pi_i)$. The doubled
comparison bound now reads
\[
 {\cal B}= A_{\rm end}:P+\sum\{\alpha^{-1}\Delta\log\det A
                                      -\alpha\Delta\Theta\},
 \qquad \Delta A=\alpha\Delta U .
\]
The inverse temperature $\beta_{\rm cmp}$ of the comparison can
be taken arbitrarily large independently of the grid parameter $\beta$. Put $B=A^{-1}$. Through $Q_*$, on every stationary step
of increment $X=\Delta Q$ and rate $\alpha=\beta s$, we have
\[
 \Delta B=-\alpha X,\quad \Delta U=A_-XA_+=A_+XA_-,
                 \qquad B_-:\Delta U=A_+:X.
\]
Include the initial step from zero with $A_-=A_+=A_0$ and zero
rate, using $B_0:U_0=A_0:Q_0$ for its log term by continuity.
Consequently
\begin{align*}
 \Delta(A:Q)-\alpha\Delta\Theta
 &=A_+:X+U_+:\Delta B+\alpha\Delta\Xi\\
 &=\Delta(B:U)+\alpha\Delta\Xi .
\end{align*}
Summing the jumps in the log integral defining $\mathcal I$ gives
\[
 \mathcal I=\log\frac{\det C_*}{\det P}+D_0:Q_0+
                     \sum_{s>0}\frac{\Delta\log\det D_s}{s}.
\]
Thus the comparison log sum through $Q_*$ is
$\beta^{-1}(\mathcal I-\log(\det C_*/\det P))$.
Complete the trial to $P$ with rate $\beta$, using
$A_{\rm end}=A_*+\beta(U(P)-U_*)$. The extra pairing less
$\beta\Delta\Theta$ equals
$m/\beta+\beta(\Xi(P)-\Xi(Q_*))-U_*:B_*$
since $P-Q_*=B_*/\beta$. The last term cancels the telescoped pairing.
Combining the log terms gives the exact finite identity
\begin{equation}\label{eq:finitevalue}
 {\cal B}=2Z_{\beta,n_0}+
       \frac{m+\log\det(\beta A_{\rm end})+\log\det P}{\beta}.
\end{equation}
For sufficiently fine grids at each $\beta\ge1$ we have
$c_\pi I\preceq A_*\preceq A_{\rm end}\preceq C_{P,\pi}(1+\beta)I$.
The last fraction therefore tends to zero in the successive limits.

\lead{Reading a score from the same grid.}
Concavity of log determinant and $\Delta C=-sX$ bound each
positive-date log contribution divided by $\beta$ by $A_+:X$.
The terminal log ratio is nonpositive. Also, by convexity of $\Xi$,
\[
 \sum\alpha\Delta\Xi\le-\sum U_+:\Delta B
           =-U_*:B_*+\sum B_-:\Delta U .
\]
Writing the covariance integral as the final difference plus
the sum of its weighted jumps gives
\[
 2Z_{\beta,n_0}\le 2\sum A_+:X+
       \beta\big\{\Xi(P)-\Xi(Q_*)-U_*:(P-Q_*)\big\}.
\]
The last term tends to zero by uniform continuity of $U$ and
$P-Q_*=O(1/\beta)$. At fixed $\beta$, replacing $A_+$ by $A_-$
in the sum costs at most
$\max\tr(X)\,\tr(A_*-A_0)$, which tends to zero.

Discard zero steps. Divide each remaining step into $L$ equal
pieces of increment $X/L$ on the straight chord. Write
$\tau=\tr X$. For each piece after the first let $Z$ be the weighted
kernel increment on the preceding piece of that same step. Then
\[
 \left\|\frac L\tau Z-A_-\frac X\tau A_-\right\|_F=o(1)
\]
uniformly at fixed $\beta$ as the largest step tends to zero.
The normalized subincrement differs from the normalized whole
increment by at most a modulus of continuity of the derivative
of $U$ on the compact interior range, since $\|X\|_F\le\tau$.
Use $\Delta U=A_-XA_+$ and $\|\Delta A\|=O_\beta(\tau)$.

Write $R=(X/\tau)^{1/2}$. By equality of column Grams choose
an orthogonal $O$ with $RA_-=O(A_-R^2A_-)^{1/2}$, extending
on the perpendicular space even at rank loss. Use
$\sqrt{\tau/L}\,R$ for the output block and $OZ^{1/2}$ for the
preceding weighted feature block. Divide each feature column by
its weight to obtain exactly~\eqref{eq:blocks}. Uniform continuity
of the positive square root on bounded positive semidefinite
matrices gives weighted gain $(A_-:X+\tau o(1))/L$.
At each first piece take the preceding features perpendicular to
the output, using extra rows. Complete the Gram by $P-Q_*$ in the
same manner. The last unused feature exists by
Section~\ref{sec:prediction}. Since $\sum\tau\le m$, the lost
score is $O_\beta(1/L)+o(1)$.

Let $\mathcal T_m$ be the closure of the undecreased data
in~\eqref{eq:output}. It is compact since the columns of both
stacked arrays have squared norm one by telescoping. Thus $(P,z)\in\mathcal R_m$ exactly when some
$(P,y)\in\mathcal T_m$ satisfies $y\ge z$ coordinatewise.
Each correlation matrix occurs by taking a single output block.
Define
\begin{equation}\label{eq:CStrees}
 F_P(\pi)=\max_{(P,y)\in\mathcal T_m}\pi\cdot y.
\end{equation}
By sample realization every such $y$ satisfies the comparison
bound. Conversely the constructed blocks bound $Z_{\beta,n_0}$
from above by $F_P(\pi)$ up to the errors just estimated. Refine
the grid, let $L$ grow and finally send $\beta$ to infinity.
Both upper and lower iterated limits of the minima therefore equal
$F_P(\pi)$. By~\eqref{eq:finitevalue} every attainable limiting
sample threshold satisfies $\pi\cdot z\le F_P(\pi)$.
\subsection{From weighted sums to simultaneous guarantees}

Taking support functions could have lost the assertion for individual scores. Here the upper estimate resolves this problem too. The function $F_P$ is differentiable throughout the positive orthant. To see this, each objective~\eqref{eq:jointCS} at a fixed path has quadratic dependence on $\pi$. At a minimizing path its Hessian in the weights has operator norm bounded uniformly as $n_0,\beta\to\infty$, locally in the positive orthant. Indeed this Hessian is
\[
       \beta\int_0^1(\chi[P]-\chi[Q_s])\,\dd s
\]
with entrywise functions. Its norm is bounded by $\beta\int\tr(P-Q_s)$ by $|\chi'|\le1$ and the Frobenius norm bound. Use~\eqref{eq:CScoercive}, $\mathcal I\ge0$ and boundedness of the minimum, the latter also immediate from the constant path $Q_s=(1-1/\beta)P$ for $\beta\ge1$. Testing the same path at $\pi\pm v$ gives, on passage to the limits,
\[
     F_P(\pi+v)+F_P(\pi-v)-2 F_P(\pi)\le C_{P,\pi}\|v\|^2 .
\]

Fix any maximizing vector $y$ in~\eqref{eq:CStrees}. The same
estimate implies
\[
 0\le F_P(\pi+v)-F_P(\pi)-v\cdot y\le C_{P,\pi}\|v\|^2
\]
by testing $y$ at both displaced weights. Thus $y$ is the gradient.

Suppose $\pi\cdot z\le F_P(\pi)$ for all positive weights.
Minimize $F_P(\pi)-\pi\cdot z$ on the compact simplex
$\sum\pi_i=1$, $\pi_i\ge\delta$, $0<\delta<1/m$.
At a minimizer take the maximizing $y$ above. Testing towards
$w_i=(1-m\delta)e_i+\delta\1$ gives
$w_i\cdot(y-z)\ge\pi\cdot(y-z)\ge0$. Thus every coordinate
of $y-z$ is at least $-\delta m(1+\|z\|_\infty)/(1-m\delta)$.
Letting $\delta\downarrow0$ and using compactness gives one
vector dominating $z$. This proves convexity at positive definite
$P$ and the asserted inclusion for all limiting sample thresholds.

For singular $P$ set $P_\eta=(1-\eta)P+\eta I$.
Replace each sample direction $v_i$ by
$\sqrt{1-\eta}\,v_i+\sqrt\eta\,e'_i$ with fresh orthonormal
directions perpendicular to the list. At each fixed small $\eta$
this changes the scores uniformly by at most
$\omega_\eta=C\sqrt{\eta\log(e/\eta)}$ with probability tending to one,
by~\eqref{eq:mod}. Thus a limiting sample threshold $z$ at $P$
gives $z-\omega_\eta\1$ in the region at $P_\eta$. Use closedness
as $\eta\downarrow0$. The same transport works for every point
of the region at $P$ by sample realization. Convex combinations
of any two lowered points at $P_\eta$ therefore belong to the
region there. Passing to the limit proves convexity at $P$.

Finally, with probability tending to one, every observed pair
of Gram and score vector belongs to a fixed compact ball
by~\eqref{eq:mod}. Fix a desired tolerance. Each point of this ball
in the region has a neighborhood within that tolerance.
Every point outside the region fails the limiting sample threshold
test just proved. Hence for some fixed neighborhood the probability
of any observation in it tends to zero. Take a finite subcover and
use the union bound on the latter neighborhoods. This proves the
uniform assertion of Theorem~\ref{th:allfits}.

\section{The cost of violating the angle condition}\label{sec:triangles}

We prove Theorem~\ref{th:threefits}. In this section agreement means
absolute sign correlation. Use the functions $J,w,H,g$ in the
agreement variable from Section~\ref{sec:CScomparison}. The variables $m$ and $a$ below are local to the
three-column calculation.

The costs of non-ultrametric triples have a history in spin glasses, including the calculation of \citet{franztriple} near the transition. We need a uniform exclusion, including triples selected by optimization and cases where one pair of directions becomes arbitrarily close. See also \citet[Example~2 and Theorem~2]{pantala} on overlap constraints and the limitations of a free energy test for the pure quadratic model. We apply the comparison of Section~\ref{sec:CScomparison} to three columns. Working with sign agreements in the interpolation matters near agreement one.

By Theorem~\ref{th:optimalangles} and compactness, in proving the estimate for $\eps\downarrow0$ we may take $y-z\to0$ and orient the directions so that all three signed agreements are positive. More explicitly any limiting configuration with deficits tending to zero and $z\in I$ has this property of the signs, which is open there. The limiting two smaller agreements coincide. Thus it suffices to exclude sufficiently small nonzero violations at the stated scale.

\lead{Subtracting the scalar answers.}
Write $h=\diag H(U_{ii})$, $W=h^{-1}$ and $E=A-h$. Subtract $2M\sum\pi_i$ from the right side of~\eqref{eq:threetrial}. The exact remainder is
\begin{equation}\label{eq:threerem}
 {\cal R}=\int\tr\big\{E([\dd Q]_\pi-W[\dd U]_\pi W)
                         +WE A^{-1} E W[\dd U]_\pi\big\}.
\end{equation}
Indeed the two scalar terms integrate to the answers by change of variable. The rest is the resolvent identity. The first term has zero diagonal contribution.

The following conventions simplify the proof. When a block of indices grows together, increasing every entry of its square by $\dd s$ at common value $s$, the rate $g(s)/\sum_{\rm block}\pi_i$ makes $A$ change only on the weighted constant direction of that block and there by $\dd H(s)$. The first term in~\eqref{eq:threerem} vanishes. The second also vanishes if $E$ kills the weighted constant vector there. We end each trial at a matrix with the required off-diagonals and $A=h$. Increase the diagonals the rest of the way on their scalar schedules, at rate $g(s)/\pi_i$ in position $i$. These can be interleaved in order of rate since $g=H^\prime$ is increasing and positive on $(0,1)$ by $H(s)=\sqrt{2/\pi}\cos(\pi s/2)^{-1/2}$. They cost zero. All rates below are for $\dd A$, with the weights already included in $[\dd U]_\pi$.

It suffices to show that along every sequence $z\in I$, $x\ge y>z$, $y-z\to0$, we can pass to a subsequence with
\begin{equation}\label{eq:trigap}
                   {\cal R}\le -c'(x-z)(y-z)^2\sum\pi_i
\end{equation}
for some $c'>0$. We consider only feasible triples of agreements. This sequential assertion gives uniform positive constants for all sufficiently small gaps by contradiction. For each fixed $\eps$, use compactness of the tested Gram set to obtain the exclusion. Indeed from violations of nonvanishing probability we could choose nested shrinking closed sets of Grams each retaining nonvanishing probability along a subsequence. Their common Gram would contradict~\eqref{eq:threetrial} and~\eqref{eq:trigap} with $s_i=M-\eps$ and $C_I>2/c'$, taking the closed violation set with product at least $C_I\eps$. The weights may depend on this limiting Gram and are fixed during the dimension limit.

\subsection{Three agreements on the same scale}
First let $a=x-z$, $b=y-z$, with $a/b$ bounded. Use weights one and designate the two larger agreements as entries $12,13$. Grow all three together to $z$. Next add, in order, the two rank-one increments
\[
 X=vv^\top,\quad Y=l ee^\top,\quad
 v=\frac{(a+b,a,b)^\top}{\sqrt{a+b}},\quad e=(0,1,-1)^\top,
 \qquad l=\frac{ab}{a+b}.
\]
Use rates $g(z)/2$ and $(1/2+\lambda)g(z)$ respectively, with $\lambda=l/(3(a+b))$. The final diagonal increments above $z$ are $a+b,a,b$, and the off-diagonals are as required. Run $A$ backwards from the diagonal prescription just given. The rates fit between $g(z)/3$ and $g(z)$. At the start of these two increments $E$ is $O(b)$ and its product with the all-ones vector is $O(b^2)$, because $(X+Y){\bf1}=2\diag(X+Y){\bf1}$ and $Y{\bf1}=0$ (here $\diag$ keeps the diagonal as a matrix). The earlier common growth therefore costs $O(b^4)$. Positivity holds throughout for small $b$, by comparison with the common growth ending with $H(z)I_3$.

The cubic term on the two increments, divided by $w(z)^3g(z)^2$, is
\begin{equation}\label{eq:localcubic}
             -\tfrac43l^3\lambda+
             \left(\frac{2l^2(a-b)^2}{a+b}+\tfrac83l^3\right)\lambda^2.
\end{equation}
We detail the calculation since the first choice $\lambda=0$ gives no saving. Let $B$ increase linearly from zero through $X$ to $B_*=X+Y$, and let $Y_{\rm rem}$ be $Y$ on the first segment and $B_*-B$ on the second. Put
\[
 T=\tfrac12(B_*-B)-\diag(B_*-B)+\lambda Y_{\rm rem},\qquad
                       L(B)_{ij}=B_{ii}+B_{jj}-2B_{ij}.
\]
Then $E=-g(z)T+O(b^2)$ and $J'(U_{ij})-W_{ii}W_{jj}=w(z)^3g(z)L(B)_{ij}+O(b^2)$. The required integral is
\[
              \int\tr(T^2\dd B)-\sum_{ij}\int T_{ij}L(B)_{ij}\dd B_{ij}
\]
with $O(b^4)$ error in the expansion. At $\lambda=0$ it is independent of subdivision, since the rate is constant and both the log determinant and $\Theta$ terms telescope. On the straight segment the terms are respectively $\tr((B_*/2-\diag B_*)^2 B_*)/3$ and $\sum (B_*)_{ij}^2 L(B_*)_{ij}/12$, both $ab(a+b)/6$. In the coefficient of $\lambda$, the trace terms vanish since $e^\top(T|_{\lambda=0})v=0$ on the first segment and $(T|_{\lambda=0})e=0$ on the second. The other terms give $l^2(a-b)^2/(a+b)$ and $-l^2(a-b)^2/(a+b)-4l^3/3$. The quadratic coefficient is $\tr(Y^2X)+\tr(Y^3)/3$. This proves~\eqref{eq:localcubic}. Its quadratic term is at most half the absolute linear term, so the saving is at least a constant times $b^3$ when $a/b$ stays bounded.
\subsection{A pair with much higher agreement}
It remains to allow $(x-z)/(y-z)\to\infty$. Write
\[
        t=x,\quad m=(y+z)/2,\quad d_0=(y-z)/2,\quad
        u_0=1-t,\qquad \Delta=t-m .
\]
Thus $d_0=o(\Delta)$. Use entries $12,13,23$ in order $x,y,z$. We have $d_0\le u_0/2$ by the triangle inequality for angles. This is the only use of feasibility here. Pass to a subsequence where $m,t$ converge. The case $t\to1$ will be included explicitly.

Use weights $1,1,p$ and a constant rate $F$ in a single intermediate increment. Take a sufficiently small fixed $\eta>0$ depending only on $I$, and put
\[
          F=\tfrac34g(t),\quad pF=(1-\eta)g(m),\qquad
          C=2d_0/\sqrt{u_0},\quad L=10d_0(\sqrt{u_0}+p).
\]
We choose $s\ge0$, $r=m-s$ and $a,b$ by
\begin{align}
 H(r+C)-H(r)-pFC&=2Fs,\label{eq:trialoffset}\\
 H(t+j)-H(t-L)&=F(j+2L+p(s\pm d_0)),\qquad
                  j=a,b\quad\text{respectively}.\label{eq:trialdiag}
\end{align}
Here and below $s=O((\eta+C)C/F)$, $0\le s\le d_0/4$, and $L\le a,b\le3L$ for small $d_0$. Indeed $F\asymp u_0^{-3/2}$ as $t$ stays bounded away from zero. The first equation has a decreasing left side in $s$, positive and $O((\eta+C)C)$ at zero. Thus $s/d_0=O((\eta+C)u_0)$. In the second, $L/u_0\to0$, so the left side divided by $g(t)$ is $(j+L)(1+o(1))$ for $L\le j\le3L$. More precisely, to see the claimed bracketing, the right side divided by $g(t)$ is $3(j+2L)/4$ up to $3p(s+d_0)/4$. This last error is at most $3L/32$, while the leading differences at the endpoints are $-L/4,L/4$. Here $p=O_I(u_0^{3/2})$, so $L\asymp_I d_0\sqrt{u_0}$. 

Grow all three to $r$, then just the first two together to $t-L$. The intermediate increment and its starting matrix are
\[
 B_{\rm inc}=\begin{pmatrix}
 L+a&L&s+d_0\\ L&L+b&s-d_0\\ s+d_0&s-d_0&C
 \end{pmatrix},\qquad
 U_*=\begin{pmatrix}t-L&t-L&r\\t-L&t-L&r\\r&r&r\end{pmatrix}.
\]
This $B_{\rm inc}$ is positive semidefinite by the Schur complement, since the upper two by two block dominates $LI_2$ and $LC\ge20d_0^2$. The off-diagonals end exactly as required. The common rate ends at $g(r)/(2+p)$, the rate for growth of the pair runs from $g(r)/2$ to $g(t-L)/2$, and the final individual rates start above $F$ by $g(r+C)>pF$ and $g(t)>F$.

\lead{What the offset accomplishes.}
Again determine $A$ backwards from $A=h$ after this increment. At its start the error matrix is exactly
\[
 E_*=
 F\begin{pmatrix}
 L+p(s+d_0)&-L&-\sqrt p(s+d_0)\\
 -L&L+p(s-d_0)&-\sqrt p(s-d_0)\\
 -\sqrt p(s+d_0)&-\sqrt p(s-d_0)&2s
 \end{pmatrix}.
\]
It kills $(1,1,\sqrt p)^\top$. While the pair grows together at value $v\in[r,t-L]$, $A$ is $E_*$ plus a matrix diagonal in the orthonormal basis of pair mean, pair difference and third coordinate, with eigenvalues $H(v),H(t-L),H(r)$ respectively. Consequently the first common segment costs zero. All matrices are positive definite. Indeed in that basis the $L$ term adds a positive multiple of the pair difference projector. The other terms are $o(1)$ even if $t\to1$, since $\sqrt p Fd_0=O(u_0^{-3/4}d_0)$ and $Fs=O(C)$. The first common segment only decreases the eigenvalue on the weighted constant direction down to $H(0)$.

On the pair segment the exact cost is
\begin{equation}\label{eq:trialpre}
          \int_r^{t-L} w(v)^2 B^\top A(v)^{-1}B\,\dd v,\qquad
 B=(pF(s+d_0),pF(s-d_0),-2\sqrt pFs)^\top .
\end{equation}
This follows by applying $E$ to the vector $(1,1,0)^\top$. All the estimates below include $t\to1$. In the indicated basis $A(v)$ dominates $1-o(1)$ times its diagonal baseline, since we can drop the positive pair difference term in $E_*$ and the rest is $o(1)$ in norm. The squared component of $B$ on the pair difference is $2(pF)^2d_0^2$, and the other two together have squared norm $O_I((\eta+C)^2d_0^2\sqrt{u_0})$. Since $w(t-L)-w(t)=O_I(L/\sqrt{u_0})=O_I(d_0)$ and changing the integration limits to $m,t$ changes the integral of $w^2$ by $O_I(d_0)$, the cost is at most
\[
  2(pF)^2d_0^2 w(t)(J(t)-J(m))
       +O_I(\eta^2 d_0^2\Delta)+o(d_0^2\Delta).
\]

\lead{Uniformity up to agreement one.}
For the inverse term on the increment, in the order first pair, then last coordinate, the following bounds hold uniformly for $0\le l\le1$ at $U_*+l B_{\rm inc}$:
\begin{align*}
 A^{-1}&\preceq C_1\diag(\sqrt{u_0},\sqrt{u_0},1),
 & W[B_{\rm inc}]_\pi W&\preceq C_1 d_0\diag(u_0^{3/2},u_0^{3/2},u_0),\\
 |E_{ij}|&\le C_1d_0
   \begin{cases}
     u_0^{-1}&i,j\le2,\\
     u_0^{-3/4}&\text{one index equal to 3},\\
     u_0^{-1/2}&i=j=3 .
   \end{cases}
\end{align*}
Indeed $A$ increases from the stated starting matrix, with both pair eigenvalues of order $u_0^{-1/2}$ before adding $E_*$. For the second bound use the diagonal entries and positivity. For the last use $F L=O(d_0/u_0)$, $\sqrt p F d_0=O(d_0 u_0^{-3/4})$, $C=2d_0/\sqrt{u_0}$ and the diagonal changes of $H$. Multiplication gives $O(d_0^3)$ for the inverse term. In the linear term the coefficient at entry $12$ is $O(L)$ since $J'$ is Lipschitz and the geometric mean of two diagonal derivatives lies between them. Thus this entry costs $O(F L^3)=O(d_0^3)$. For $i=1,2$ at entry $i3$, $U_{i3}=m+O(d_0)$, $W_{ii}=w(t)+O_I(d_0)$, $W_{33}=w(m)+O_I(C)$. Importantly $w(t)C=O_I(d_0)$. The coefficient at either entry is therefore $w(m)(w(m)-w(t))+O_I(d_0)$, while the error varies linearly from $-F\sqrt p(s\pm d_0)$ to zero. Integration including both transposes gives the total increment cost
\begin{equation}\label{eq:trialmain}
             -2pF(d_0^2+s^2)w(m)(w(m)-w(t))+O_I(d_0^3).
\end{equation}
Convexity of $D(q)=H(K(q))$ gives
\[
          w(m)(w(m)-w(t))
               \ \ge\ g(m) w(t)(J(t)-J(m)).
\]
Moreover the left side is bounded below by $c_I\Delta$ by strict decrease of $w$ with slope bounded away from zero in this range. Indeed $D^\prime(J(m))=g(m)/w(m)^2$. Since $pF=(1-\eta)g(m)$, the sum is at most $-c_I'\eta d_0^2\Delta$ for $\eta$ sufficiently small, then $d_0$ sufficiently small. Here $d_0^3=o(d_0^2\Delta)$. This proves~\eqref{eq:trigap} and the lower bound.
\subsection{The sharp price of a triangle in the interior}
In fact the calculation and Theorem~\ref{th:allfits} give a two-sided result. Fix all three agreements $x\ge y>z$ before the dimension limit, in a compact interval inside $(0,1)$ with $y-z$ sufficiently small. The least possible maximum deficit from $M$, allowing vanishing errors as dimension grows, has order
\begin{equation}\label{eq:trisharp}
                          (x-z)(y-z)^2 .
\end{equation}
The lower bound holds with full sample access and even at nonvanishing success probability. The upper bound holds in probability within any diverging sublinear product budget. Indeed~\eqref{eq:trigap} already has this stronger order. For comparable gaps the two orders agree up to constants, and for the other case the saving was of order at least $d_0^2\Delta$.

Here are construction details. Write $a=J(x)$, $b=J(y)$, $c=J(z)$. Grow a Gram matrix $P(v)$ of three vectors with all diagonal entries $v$ from zero to one. The off-diagonals $12,13,23$ grow together up to $c$, then only $12$ continues to grow with the diagonal up to $a$. Over the next interval of length
\[
                         l=\min\{2(a-c),(1-a)/2\}
\]
increase only $13$ among the off-diagonals, at slope $\theta=(b-c)/l\le1/2$. Freeze all off-diagonals thereafter. Both $P$ and $K[P]$ are increasing in positive semidefinite order. Denote their derivative matrices by $U,V$. For $P$ this follows from the explicit slopes. For $K[P]$ the only case requiring a check is the interval of length $l$. There $V/D(v)^2$ has the same diagonal as $U$ and the only off-diagonal slope is reduced from $\theta$ to $\theta K'(P_{13})/K'(v)$ and its transpose.

The simultaneous gains
\[
                  \int_0^1 (U^{1/2} V^{1/2})_{ii}\,\dd v
\]
are attainable with Gram $P(1)$. On a uniform grid take each
$R_i$ to be the positive square root of the increment of $P$
and $S_i$ that of the increment of $K[P]$ on the same interval.
They satisfy~\eqref{eq:blocks}. The score~\eqref{eq:output}
pairs successive intervals. On compact smooth pieces the sum
converges by continuity of the square root, including at singular
matrices. The finitely many straddling terms vanish. The terminal
tail costs a vanishing amount by Cauchy--Schwarz and continuity
of $P,K[P]$. Now apply Theorem~\ref{th:allfits}.

Off the exceptional interval $V=D(v)^2U$. On it the operator norm of the difference between $U^{1/2}$ and $V^{1/2}/D(v)$ is at most $C\theta(a-c)$. Indeed both normalized matrices have eigenvalues bounded below by $1/2$ and are diagonal in the pair sum and difference basis. Here $l\asymp_I a-c$, $v-P_{13}\le3(a-c)$ and $v\le(1+a)/2$. Their differing entry before taking roots is bounded by $C\theta(v-P_{13})$. Each column of either normalized square root has unit norm, so the deficit costs at most $C l\theta^2(a-c)^2$ by squared distance. This is at most a constant times~\eqref{eq:trisharp}. For feasible triples with $y-z$ bounded below in this compact range, the upper bound follows simply by using fixed directions with the required Gram, of limiting gains zero. At $y=z$ use Theorem~\ref{th:optimalangles}. This proves Theorem~\ref{th:threefits}.

\section{Paths above a common score threshold}\label{sec:treepath}

We prove Theorem~\ref{th:paths}. A short path would give a short
chain of good directions. To rule this out, we will charge each
direction for its own loss over a range of heights before taking
a maximum over the chain.

\subsection{How a separation grows}
View each output column $q$ in~\eqref{eq:blocks} as the orthogonal
sum of its $R_i$ columns $q_i$. Denote its deficit by $e(q)=M-g(q)$,
where $g(q)$ is its entry in~\eqref{eq:output}. Let $s_i(q)$ be
the corresponding $S_i$ column and set $q_N=0$. Write $P_n$ for
projection onto the first $n$ blocks, starting with $P_0=0$.
For a pair $q,p$ put
\[
 X_n=\|P_n q\|^2,\qquad U_n=\|P_n p\|^2,\qquad
 Y_n=\langle P_n q,P_n p\rangle,\qquad T_n=X_n+U_n-2Y_n .
\]
Use $x_n,u_n,y_n,d_n$ for their forward differences, so
$d_n=\|q_n-p_n\|^2$. Both $Y_n$ and $y_n$ can have either sign.
The charge to one vector at step $n$ is
\[
 c_n(q)=X_{n+1}x_n^2+x_n-\|\omega(X_{n+1})s_n(q)\|^2+
                   \|q_{n+1}-\omega(X_{n+1})s_n(q)\|^2 ,
\]
where $\omega=1/D$ in the mass variable with $\omega(1)=0$.
All three terms are nonnegative, counting the middle difference as
one term. We claim
\begin{equation}\label{eq:charge}
           D(0)\sum_{n<N}c_n(q)\le64e(q).
\end{equation}
On a step $[v,w]$ the left integral loss in~\eqref{eq:blockdef}
is at least $D(0)w(w-v)^2/32$. Indeed
$4(D(t)-D(v))\ge D(0)t(t-v)$ by the same fourth-power identity.
Integrate over the upper half of the step. For the middle difference
integrate $1-r^2$ with $r=\omega(w)D(t)\in[0,1]$. Since
$D(0)(1-r^2)\le2D(t)(1-r)$, its cost is covered by twice the
right integral loss. The squares are already in~\eqref{eq:blockdef}.
Keeping these losses in the proof there gives~\eqref{eq:charge}.

Fix $1/2<b<1$. Suppose both masses lie in $[1/2,b]$ at $n,n+1$
and $T_{n+1}\le1/2$. Put
$\ell=(1-b^2)/16$, $B=4/(1-b^2)^2$ and $c_n=c_n(q)+c_n(p)$.
Then
\begin{equation}\label{eq:growprefix}
 d_n+\ell T_{n+1}x_n
 \le d_{n+1}+B T_{n+1}d_n+3c_n+4\sqrt{d_{n+1}c_n}.
\end{equation}
Replace both vectors at height $n+1$ by their weighted features.
The squared distance is at most $d_{n+1}+2c_n+4\sqrt{d_{n+1}c_n}$.
Its diagonal terms are at least $x_n-c_n(q)$ and $u_n-c_n(p)$.
Write $X=X_{n+1}$, $U=U_{n+1}$ and $Y=Y_{n+1}$. Since $Y_n,Y\ge0$,
convexity of $K$ bounds the cross term before multiplication by two
by $\rho y_n$ even if $y_n<0$, where $\rho=K'(Y)/(D(X)D(U))$.
Use
\[
 1-\rho^4=\frac{(X-U)^2+(XU-Y^2)(2-Y^2-XU)}{(1-Y^2)^2}.
\]
Since $(X-U)^2+4(XU-Y^2)=(X+U+2Y)T_{n+1}$, this gives
$\ell T_{n+1}\le 1-\rho\le B T_{n+1}$.
Substitute $2y_n=x_n+u_n-d_n$ to obtain~\eqref{eq:growprefix}.

\lead{A block of heights.}
Fix $0<h\le1/2$. On $j,\ldots,k$ suppose the masses stay in the
band and $T_{k+1}\le h$. Set $H=X_k-X_j$ and $C=\sum_{j\le n<k}c_n$.
For any $0\le\gamma\le\ell T_j$ we have
\begin{equation}\label{eq:blockcharge}
    4Bh^2\le\gamma H\quad\Longrightarrow\quad
              (\gamma H)^2\le336h C .
\end{equation}
Indeed set $w_n=X_k-X_n$ and $F_n=w_nd_n+\gamma w_n^2/2$.
Multiply~\eqref{eq:growprefix} by $w_{n+1}$. Since $w_n-w_{n+1}=x_n$
and $T_n$ is increasing,
\[
 F_n-F_{n+1}\le H(Bh d_n+3c_n+4\sqrt{d_{n+1}c_n})+7c_n .
\]
Here $x_nd_n+\gamma x_n^2/2\le7c_n$ by $d_n\le2(x_n+u_n)$
and the mass lower bound. Since $F_k=0$, summation gives
\[
 \gamma H^2/2\le H(Bh^2+3C+4\sqrt{h C})+7C .
\]
Both sums of squared steps, shifted and unshifted, are at most $h$.
Under the premise of~\eqref{eq:blockcharge} absorb the first term
and use $H\le1$ to get $\gamma H^2\le40C+16H\sqrt{hC}$.
Multiply by $\gamma\le h$ and complete the square.

\subsection{Following the cost through a chain}
Let consecutive vectors in a finite ordered list have distance
at most $h$. Assume every mass step ending at mass at least $1/2$
is at most $h$. For $I$ a contiguous sublist define
\[
 B_i(I)=\max_{q\in I}\|P_iq\|^2,\quad
 C_i(I)=\max_{q\in I}\sum_{n=i}^{N-1} c_n(q),\quad
 D_i(I)=\max_{q,p\in I}\|P_iq-P_ip\|^2.
\]
The maximum in $C_i$ is taken \emph{after} summing over heights.
Fix a sufficiently large $A$ depending only on $b$.
For each integer $k\ge0$, if $I$ has at most $2^k$ edges, all
masses at $i$ are at least $1/2$ and $D_i(I)\ge h$, we claim
\begin{equation}\label{eq:chainbudget}
                 b-B_i(I)\le A k h+C_i(I)/h^2 .
\end{equation}

Induct on $k$. There is nothing to prove for one edge since
$h^2<h$. Suppose the claim fails at $k+1$. For any contiguous
sublist $J\subset I$ with at most $2^k$ edges, let $n=n(J)\ge i$
be the first height with $B_n(J)\ge b$ or $D_n(J)\ge h$.
It exists since the terminal masses are one. Put $L=L(J)=B_n(J)-B_i(I)$.
By induction at $n$, or directly if the upper mass was reached,
\begin{equation}\label{eq:growchain}
        L> A h+\frac1{h^2}\min_{q\in J}\sum_{v=i}^{n-1}c_v(q).
\end{equation}
Indeed $C_i(I)-C_n(J)$ dominates this minimum, by testing a
maximizer for $C_n(J)$.

Bisect $I$ in edge count, sharing the cut vertex. One half has
$D_i(J)\ge h/4$ by the triangle inequality. Thus there is a
shortest sublist $J$ of at most $2^k$ edges satisfying
\[
                  D_i(J)^2 L(J)\ge A h^3/16.
\]
Write $d=D_i(J)$ and $L=L(J)$. We have $n>i$, $d<h$,
$L\le1$ and $h^2\le d/64$ for $A$ large. The mass step bound
gives $n\ge i+3$ since $L>Ah$. Every vector of $J$ gains mass at
least $L/4$ between $i$ and $n-2$. Indeed some vector gains
at least $L-2h$, and the norms of the projections onto these
intervening blocks differ by at most $\sqrt h$ since $D_{n-2}(J)<h$.

Call a vertex cheap if its charge from $i$ through $n-1$ is
less than $4096 L h^2$. At least one is cheap by~\eqref{eq:growchain}.
Any two cheap vertices have squared distance less than $d/64$
at $i$. Otherwise apply~\eqref{eq:blockcharge} from $i$ to $n-2$
with $\gamma=\ell d/64$ and $H\ge L/4$. Indeed
\[
  (\gamma H)^2\ge\ell^2 d^2 L^2/256^2
             \ge\ell^2 A L h^3/2^{20}.
\]
Since $L>Ah$, taking $A$ large ensures the premise and forces
combined charge at least $8192 Lh^2$, a contradiction.

Between vertices attaining $d$, the cheap vertices therefore
leave a contiguous sublist of expensive vertices with squared
diameter at least $d/64$. If there are no cheap vertices between
the two, take this whole intervening list. Otherwise consider the
pieces before the first and after the last cheap vertex there.
If both pieces had smaller diameter, crossing them, the two boundary
edges and the stretch between the cheap vertices would cover less
than $5\sqrt d/8$ in projected distance. This is impossible.
The resulting sublist $J'$ is strictly shorter since $J$ has a cheap
vertex. Its stopping height is at least $n$. Hence by~\eqref{eq:growchain}
$L(J')>4096 L$, so $D_i(J')^2 L(J')\ge d^2 L$. This contradicts
minimality and proves~\eqref{eq:chainbudget}.

\subsection{Transferring a lower bound for chains}
Fix $0<a<1$. For a list with endpoint inner product at most $a$ use
\[
       a_0=1-(1-a)/8,\qquad b=(1+a_0)/2.
\]
Assume consecutive vectors are within $h$ and every deficit is at
most $\eps=c_1h^2$. For sufficiently small $c_1>0$,~\eqref{eq:charge}
ensures the mass step bound above. Take the first height $i$ where
every mass is at least $a_0$. The smallest is at most $a_0+h$.
The projected endpoints have distance at least
$\sqrt{2(1-a)}-2\sqrt{1-a_0}>0$. If $B_i$ exceeds $(a_0+b)/2$,
start at a vector of smallest mass and proceed toward one of largest
mass up to the first crossing of $(a_0+b)/2$. The overshoot is at
most $2h$ since projection does not increase distances. The resulting
sublist has diameter bounded below by the difference of the extreme
norms. Thus for small $h$, in either case~\eqref{eq:chainbudget}
applies to a list with left side bounded below by $(b-a_0)/4$.
Choose $c_1$ small enough that the cost term, at most $64c_1/D(0)$,
is less than half this bound. With $m_0$ edges in the original list,
use $k=\lceil\log_2 m_0\rceil$ to obtain
\begin{equation}\label{eq:chainlower}
                       \log m_0\ge c/\sqrt\eps .
\end{equation}

Apply this with $a=(1+b_{\rm end})/2$, where $b_{\rm end}$ is
the endpoint parameter in Theorem~\ref{th:paths}, and set
$h=\sqrt{2\eps/c_1}$. For a proposed length cap $L$, sample a
putative good curve at arc lengths $0,h/4,2h/4,\ldots$ and include the final endpoint. This gives at most $1+4L/h$ edges. At fixed
$\eps,L$ the list size is bounded independently of dimension.
Pad by repetition. The uniform assertion of Theorem~\ref{th:allfits}
and the definition of the region give finite blocks with deficits
at most $2\eps$ and Gram error as small as required compared with
$h^2$ and $1-b_{\rm end}$. The original chain in these blocks has
steps at most $h$ and endpoint inner product at most $a$.
Remove the padding before applying~\eqref{eq:chainlower}. Therefore
$1+4L/h\ge\exp(c/\sqrt{2\eps})$, proving the lower bound after
decreasing the exponent constant.

\subsection{Building a path of the same order}

Here $n_*$ counts blocks, independently of the sample size. Number them from one, so the first corresponds to $R_0$ in~\eqref{eq:blocks}. Use
heights $1,\ldots,n_*$ and put $X_0=0$,
\[
 X_i=1-(1-i/n_*)^2,\qquad x_i=X_i-X_{i-1}
             =(2(n_*-i)+1)/n_*^2 .
\]
For any finite mesh of angles $\theta\in[0,\pi/2]$ including
both endpoints, start with $Q_0=0$ and
$Q_1(\theta,\varphi)=x_1\cos(\theta-\varphi)$. Recursively put
\[
 Q_{i+1}-Q_i=\frac{x_{i+1}}{\Delta K(X_i)}
                  \big(K[Q_i]-K[Q_{i-1}]\big),
 \qquad \Delta K(X_i)=K(X_i)-K(X_{i-1}).
\]
These increments are positive semidefinite by
Section~\ref{sec:prediction}, with diagonal $x_{i+1}$.
The two endpoint columns stay orthogonal. Take the next output
block parallel to the preceding features with the indicated
square root multiplier. With $x_{n_*+1}=0$ the common score is
\[
             g=\sum_{i=1}^{n_*}\sqrt{x_{i+1}\Delta K(X_i)}.
\]
On each cell Cauchy--Schwarz gives
$\int_{X_{i-1}}^{X_i}D(q)\,\dd q\le\sqrt{x_i\Delta K(X_i)}$.
Subtract the delayed pairing to obtain
\[
 M-g\le \sum_{i=1}^{n_*}\big(\sqrt{x_i}-\sqrt{x_{i+1}}\big)
             \sqrt{\Delta K(X_i)}.
\]
For $j=n_*-i\ge1$ we have $K'(X_i)\le n_*/j$, so
$\Delta K(X_i)\le x_i n_*/j\le3/n_*$. Thus the terms before
the last telescope to at most $\sqrt{3x_1/n_*}\le3/n_*$.
The last term is at most $\sqrt{x_{n_*}}=1/n_*$. In particular
$g\ge M-4/n_*$.

For two angles let $q_i=Q_i(\theta,\varphi)$, $T_i=X_i-q_i$
and $d_i=T_i-T_{i-1}$. The $q_i$ increase from zero by scalar
monotonicity, and $d_i\ge0$ by positivity of the increments.
We claim that for $1\le i<n_*$ and $j=n_*-i$,
\begin{equation}\label{eq:arcdiff}
 d_{i+1}\le d_i+T_i/j .
\end{equation}
Write $x=X_{i-1}$, $y=X_i$ and $r=1+1/j$. Since
$1-x=r^2(1-y)$, for $0\le t\le x$ we have
\[
 1-(x-t)^2\le r^2(1-(y-t)^2),\qquad K'(y-t)\le rK'(x-t).
\]
The first inequality follows by comparing the two factors separately.
Write $F_i=K(X_i)-K(q_i)=\int_0^{T_i} K'(X_i-t)\dd t$.
Subtract the integrals on their common interval and bound the
extra interval by $K'(y)d_i$. This gives
\[
 F_i-F_{i-1}\le K'(x)\big((r-1)T_{i-1}+r d_i\big).
\]
The recursion multiplies this difference by
$x_{i+1}/\Delta K(X_i)\le 1/K'(x)$, proving~\eqref{eq:arcdiff}.

The quantity $E_i=T_i+\sqrt{n_*-i}\,d_i$ now satisfies
\[
 E_{i+1}\le T_i+(1+\sqrt j)(d_i+T_i/j)
 \le (1+2/\sqrt j)E_i
 \le \exp\big(4(\sqrt j-\sqrt{j-1})\big) E_i .
\]
Summing the exponents and using $E_1\le e^{\sqrt{n_*}}T_1$
yields $T_{n_*}\le e^{5\sqrt{n_*}}T_1$.
Since $T_1=x_1(1-\cos(\theta-\varphi))\le(\theta-\varphi)^2/2$,
the terminal chord is at most $e^{5\sqrt{n_*}}|\theta-\varphi|$.

Take $n_*=\lceil16/\eps\rceil$. Choose $\delta>0$ so that
\eqref{eq:mod} gives score variation at most $\eps/2$ within
distance $\delta$ with probability tending to one. Divide the
quarter circle into $m$ equal pieces with
$h=(\pi/2)e^{5\sqrt{n_*}}/m\le\min(1/2,\delta/4)$.
For fixed $\eps$ the list is finite. By Theorem~\ref{th:allfits}
we can realize its terminal Gram exactly with all scores at least
$M-\eps/2$ with probability tending to one.

Join the resulting consecutive directions by line segments and
normalize each point to the sphere. Before normalization every
point lies within $h$ of a vertex, so its norm is at least $1/2$.
On this set normalization is $4$-Lipschitz by the triangle inequality.
Thus every normalized point is within $\delta$ of a vertex, and
the total length is at most $4mh=2\pi e^{5\sqrt{n_*}}$.
The endpoints are orthogonal. This proves Theorem~\ref{th:paths}.

\section{Formal statements and provenance}\label{sec:lean}

The population part of the Lean~4 source uses finite label types and arbitrary
finite-dimensional real inner product spaces. The probability law is
the normalized integral against \(\exp(-\nm{x}^2/2)\).
The code identifies the resulting product integral for \(b_k\) and
proves \(\cL=d-2J\) for the integral of the minimum squared distance.
The entry module is \code{GaussianQuantization}. The following
declarations are in the namespace \code{Lloyd.Geometry}.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Claim & Lean declaration\\
\midrule
Theorem~\ref{th:main} & \code{classification}, \code{optimal\_orbit}, \code{min\_exists}\\
Theorem~\ref{th:dimension}, bound and rank & \code{sharp\_bound}, \code{strict\_below}, \code{pair\_dimension}\\
Growth and stability & \code{strict\_growth}, \code{stable\_gram}\\
Theorem~\ref{th:faces}, tests and masses & \code{centroidal\_tests}, \code{gaussian\_rigidity}\\
Improving move & \code{two\_site\_escape}\\
Normalizations & \code{iid\_maximum}, \code{normal\_mass}\\
\bottomrule
\end{tabular}
\end{center}

The formal argument proves the analytic inputs to the face comparison,
including the midpoint inequality, strictness, smoothing limits and
matched-tail inversion. The hypotheses of the auxiliary comparison
lemmas are constructed from the sites. The population theorems require no
supplied face or transport data. The check uses Lean~4.33.1 and
Mathlib at revision \code{0df444a360ea}. The printed dependencies
of the main results use only propositional extensionality, classical
choice and quotient soundness. Formal checking concerns the statements
in the code. The correspondence of those statements with the intended
problem and the assessment of prior work require separate judgment.
The \href{https://github.com/joshnunley/gaussian-k-means-rigidity/tree/v2.0.0}{Lean sources, theorem guides and build logs}
for both parts are available at \code{joshnunley/gaussian-k-means-rigidity},
tag \code{v2.0.0} (commit \code{3d09923b7b89}).

For the sample part, the declaration
\code{Lloyd.Joint.optimal\_region} proves the equivalence of
\((P,M\1)\in\mathcal R_m\) and the signed hierarchy condition
in~\eqref{eq:hier}. The formal proof starts from the finite matrices
in~\eqref{eq:blocks}--\eqref{eq:output}.
The declaration \code{Lloyd.Joint.finite\_hierarchy} proves the
rounding estimate~\eqref{eq:rounding} for unit Gram data with all
scores at least $M-\eps$ and the joint data sufficiently close to the
region. The declaration \code{Lloyd.Joint.path\_witness} shows that
a short high-scoring curve with separated endpoints implies the
existence of a list separated from the region. Its proof samples the
curve. The list size and tolerance depend only on the endpoint bound
and $\eps$. In the other direction,
\code{Lloyd.Joint.path\_target} constructs a feasible finite target
for any positive continuity radius and $0<\eps\le1$. An exact Gram realization
with each score at least its target minus $\eps/4$ yields the desired
path if the score varies by at most $\eps/2$ within that radius.
For independent Gaussian rows,
\code{score\_formula} and \code{empirical\_gain} check the normalization
and the distortion reduction. The results \code{score\_log\_modulus}
and \code{score\_uniform\_bound} give~\eqref{eq:mod}.
The identities \code{innovation\_gram}, \code{kernel\_order} and
\code{kernel\_linear} check the prediction increment and the two
matrix inequalities of Section~\ref{sec:prediction}. In the namespace \code{Lloyd.Joint.Trial}, \code{replacement}
proves the fractional moment comparison in
Section~\ref{sec:replace}. The declaration \code{TrialBound.transfer}
takes a finite Gaussian moment estimate as a hypothesis and
deduces the weighted bound for all limiting sample thresholds.
The declaration \code{upper\_iff\_persistence} checks the
finite-cover reduction to such thresholds. In the subnamespace
\code{Quad}, \code{Schedule.trial} supplies the moment estimate
at every positive-rate finite comparison path.
The declarations \code{Plan.start}, \code{Plan.push} and
\code{Plan.upper} cover the finite bound also at zero rates.
The result \code{no\_jump} rules out a nonzero limit of
adjacent increments assuming the stationarity identity, the
one-cell tests with vanishing errors, and convergence to interior
endpoint data with positive definite $B_\pm$.
The initial step is included by \code{initial\_adjacent}.

These proofs use exact real inequalities and no external numerical
certificate. The declarations \code{transfer\_paths} and
\code{transfer\_angles} assume uniform proximity to the region and
fixed-target realization. Under the former hypothesis alone,
\code{transfer\_rounding} uses a single event on triples for all
finite list sizes. Under the latter hypothesis and the dimension
regime, \code{transfer\_obstruction} proves the size obstruction
following Theorem~\ref{th:paths}. The continuous comparison, existence and
stationarity of the minimizers, derivation of the one-cell tests,
optimization, product algorithm, convexity and sharp three-fit estimates remain
outside the verified statements in this release.

\lead{Authorship and AI use.}
Joshua Nunley directed the research and selected the questions.
OpenAI Codex (GPT-6) was used extensively to develop the mathematics,
write proofs, construct the Lean formalization, prepare the text and
run checks. Separate model reviews informed the exposition and the
choice of references. The comparison in Section~\ref{sec:soft} builds
on \citet{tanaka}. The worked square and the comparison with the
classical Hessian formula are explanatory calculations outside the
formalization. The contributor reports the extent of human checking
separately in the revision declarations. Model reviews supply no human attestation.

\end{document}